\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{array,booktabs,enumitem,fancyhdr}
\DeclareFontFamily{OT1}{atgbold}{}
\DeclareFontShape{OT1}{atgbold}{bx}{n}{<-> cmbx12}{}
\SetMathAlphabet{\mathbf}{normal}{OT1}{atgbold}{bx}{n}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{rsfs}{}
\DeclareFontShape{U}{rsfs}{m}{n}{<-> rsfs10}{}
\DeclareFontShape{OMS}{cmsy}{m}{n}{<-> cmsy10}{}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Exact Catalysis and Galois Orbits in Arithmetic Tensor Geometry},pdfauthor={Chunqing Liu, Chuyu Liu},
 pdfkeywords={arithmetic tensor geometry (ATG), exact catalysis, tensor restriction, normal closure, Galois orbits, equivariant matching, Smith normal form}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{table}{section}
\numberwithin{equation}{section}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-1.4em plus -.2em minus -.2em}{.62em}{\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-1.05em plus -.2em minus -.1em}{.40em}{\normalsize\bfseries}}
\renewenvironment{table}[1][]{\par\addvspace{.65em}\noindent\begin{minipage}{\linewidth}\def\@captype{table}}{\end{minipage}\par\addvspace{.65em}}
\long\def\@makecaption#1#2{\centering\small\textbf{#1}\quad #2\par\vspace{6pt}}
\makeatother
\newtheoremstyle{paper}{0.65em}{0.55em}{\normalfont}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{rem}[thm]{Remark}

\setlist{leftmargin=2.0em,itemsep=0.25em,topsep=0.4em,parsep=0pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\N}{\mathbb Z_{>0}}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathfrak P}
\newcommand{\CC}{\mathcal C}
\newcommand{\om}{\Omega}
\newcommand{\onet}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\tens}{\boxtimes}
\newcommand{\allD}{\mathcal D}

\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\thref}[1]{Theorem~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\propref}[1]{Proposition~\ref{#1}}
\newcommand{\corref}[1]{Corollary~\ref{#1}}
\newcommand{\absnorm}{N_{E/\Q}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{18}{23}\selectfont\bfseries Exact Catalysis and Galois Orbits\\in Arithmetic Tensor Geometry\par}
\vspace{0.85em}
{\large Chunqing Liu\qquad Chuyu Liu\par}
\end{center}
\begin{abstract}
\noindent
Let $E$ be a number field of degree $d\ge2$ with normal closure $M$ and put $G=\Gal(M/\Q)$.
In $E$ let $R$ be an order with multiplication tensor $A$. Scaling the output by $\alpha\in R$ gives $C_\alpha$, where $m=N_{E/\Q}(\alpha)>0$.
We study exact conversion of one copy of $A^{\oplus(d-1)}\oplus mA$ into $C_\alpha^{\oplus d}$. Each of the three maps has denominator dividing $D$, and the catalyst must be returned entry by entry.

Fix a splitting denominator $H$ as in \eqref{eq:H}. A conversion induces one equivariant matching that satisfies the closed-walk inequalities simultaneously at all finite places away from $H$. Under the hypotheses of \thref{t:matching}, integer potentials give an integral realization.
Suppose that at a good prime $p\nmid H$ exactly one embedding gives $\alpha$ positive valuation and $v_p(m)>3v_p(D)$. Among the Galois orbits of primitive summands of the catalyst over $M$, at least one is free. Each effective auxiliary dimension is therefore at least $|G|=[M:\Q]$. Equality at one site forces the rational center to be isomorphic to $M$.
If also $(m,H)=1$, $H\mid D$ and conversion is feasible, a witness attaining this bound at one site exists exactly when $G$ contains a $d$-cycle on the embeddings.
Under these same assumptions, if there is no such cycle, the minimum width is $3|G|/2$ or at least $2|G|$. The former occurs exactly when $d$ is even and the action admits a regular subgroup of type $\mathrm{C}_2\times \mathrm{C}_{d/2}$.

In the notation of \eqref{eq:UV}, assume $(m,H)=1$, $HU\mid D$, $W>1$, concentration at every $p\mid W$, and a $d$-cycle. One witness of minimum format then attains the bounds on every determinantal divisor.
In \sect{s:common} one $\beta$ defines $s$ tasks. Assume the cycle, coprimality and spacing hypotheses there and concentration at every $p\mid t$, where $t=N_{E/\Q}(\beta)>1$. The minimum width is $|G|$ for each task and $|G|d^{s-1}$ for a shared catalyst.
\end{abstract}
\noindent{\footnotesize\textbf{Keywords}\quad Arithmetic tensor geometry (ATG), exact catalysis, tensor restriction, normal closure, Galois orbits, equivariant matching, Smith normal form.\par}

\section{Introduction}\label{s:intro}

Evaluating either of the following polynomials at $3$ gives $29$.
\begin{equation}\label{eq:numbered-display-intro-01}
 f_+(x)=x^3+x^2-2x-1,\qquad f_-(x)=x^3+2.
\end{equation}
For each polynomial choose a root $\theta$. In the basis $1,\theta,\theta^2$ write $A$ for the multiplication table. Multiplying each output by $\alpha=(3-\theta)^7$ gives $C_\alpha$. We wish to convert the direct sum of $A,A,29^7 A$ into the direct sum of three copies of $C_\alpha$.
Over the rationals we can correct each output separately. Now require the denominators of all three maps to divide \mbox{$42\cdot29^2$}. We may enlarge each site by an auxiliary space, provided that exactly the same auxiliary tensor occurs on both sides.

The least auxiliary dimension at each site is three for the first polynomial and six for the second. At $29$ both examples have one valuation equal to $7$ and two equal to zero. Why do identical valuation data give different dimensions? The splitting fields have degrees three and six.
The link is a Galois orbit. At a good prime, concentration and a positive deficit force a free orbit of primitive summands of the catalyst over the splitting field. Each summand uses at least one dimension at each site. \sect{s:examples} gives the two computations.

\subsection{Exact conversion of a single copy}

We write $\N$ for the positive integers and call the three factors of a tensor of order three its \emph{sites}. For a bilinear map $f$, our convention for the coefficient tensor is $f(e_a,e_b)=\sum_c T_{abc}e_c$. Thus the action on $T$ by $(F_1,F_2,F_3)$ represents the bilinear map $F_3f(F_1^{\mathrm T}x,F_2^{\mathrm T}y)$.
Direct sums use simultaneous blocks at all three sites. The product $\tens$ pairs the indices at each site.

For integer tensors $X,Y$ of the same format and $D\in\N$, call an integer tensor $0\ne K\in\Z^{n_1}\otimes\Z^{n_2}\otimes\Z^{n_3}$ a \emph{catalyst at denominator $D$} if there are three square integer matrices of the appropriate sizes such that
\begin{equation}\label{eq:exact}
 (F_1\otimes F_2\otimes F_3)(X\tens K)=D^3(Y\tens K).
\end{equation}
The tensor $K$ and the three matrices form a \emph{witness}. Each matrix may mix the original and auxiliary indices. Dividing each $F_i$ by $D$ gives an \emph{exact catalytic conversion}. The same nonzero $K$ is returned entry by entry, and $D$ need only be a common denominator.
Write $\allD(X,Y)$ for the set of feasible denominators $D$. The \emph{ambient auxiliary dimension} at site $i$ is $n_i$. The width of a witness is $\max_i n_i$. At fixed $D$ the \emph{integer catalyst width} $\mu(D)$ is the minimum over witnesses, with value $\infty$ if none exist.
Thus $\mu(D)=1$ exactly when no catalyst is needed, since in dimension one we may cancel the nonzero integer $K$. Let $s_i(K)$ be the rational rank of the flattening at site $i$, called the \emph{effective dimension}. We have $s_i(K)\le n_i$ and shall give lower bounds separately at each site.
For \emph{shared exact catalysis}, one chooses a single nonzero integer $K$ for all tasks. For each task there must exist a triple of matrices satisfying \eqref{eq:exact} with its own data.

Let $E$ be a number field of degree $d\ge2$ and let $R\subset E$ be an order, that is, a subring containing $1$ whose additive group is a full lattice in $E$ (a free $\Z$-module of rank $d$ spanning $E$ over $\Q$). It need not be the ring of integers of $E$. Choose a basis of $R$ over $\Z$ of the form $b_1=1,b_2,\ldots,b_d$. This is possible since $R\cap\Q=\Z$.
For $a\in R$ let $C_a$ denote the coefficient tensor of $R\times R\to R,\ (x,y)\mapsto axy$ and put $A=C_1$. Our general problem concerns two direct sums with equally many summands,
\begin{equation}\label{eq:general}
 T(x)=\bigoplus_{j\in B} C_{x_j},\qquad T(y)=\bigoplus_{k\in B} C_{y_k},
 \qquad x_j,y_k\in R\setminus\{0\},
\end{equation}
where $B$ is a nonempty finite set. We study in detail the pair
\begin{equation}\label{eq:family}
 X=A^{\oplus(d-1)}\oplus mA,\qquad
 Y=C_\alpha^{\oplus d},\qquad 0\ne\alpha\in R,\quad m=\absnorm(\alpha)>0 .
\end{equation}
Here we require the ordinary field norm to be positive. Call the designated $mA$ summand the \emph{heavy block} and the others \emph{ordinary blocks}. The order of the summands is immaterial. We distinguish the cyclic group $\mathrm{C}_r$ of order $r$ from the weighted tensor $C_a$.

\subsection{A denominator for splitting}

Fix the normal closure $M$ and put $G=\Gal(M/\Q)$ and $\om=\Hom_\Q(E,M)$. The action of $G$ on the embedding set $\om$ by left composition is transitive and faithful, since the images of the embeddings generate $M$. We write $\OO_M$ for the ring of integers of $M$ and $G_z$ for the stabilizer of a point $z$ in any $G$-set. Set $P=(\tau(b_a))_{\tau,a}$ and choose a positive integer $H$ with
\begin{equation}\label{eq:H}
                       HP^{-1}\in\operatorname{Mat}_d(\OO_M).
\end{equation}
We call $H$ a \emph{splitting denominator}. For the trace-dual basis $b^a$ we have $(P^{-1})_{a\tau}=\tau(b^a)$. The adjugate of the trace matrix shows that \eqref{eq:H} holds with $H=|\disc R|$.
Conversely, $(\det P)^2=\disc R$ shows that every prime dividing the discriminant divides $H$. For background on valuations and trace duality see \cite{milne2020}. For our chosen splitting denominator a prime is \emph{good} if $p\nmid H$. Such a prime is unramified in $M$ by the inertia argument in \sect{s:cost}. Complete splitting is unnecessary.

In $M$, for a rational prime $p$ and a prime ideal $\PP$ above it, normalize $v=v_\PP$ by $v(p)=1$. For \eqref{eq:family} we have
\begin{equation}\label{eq:numbered-display-intro-02}
 \sum_{\tau\in\om}v(\tau\alpha)=v_p(m)=e_p,\qquad
 \delta_p=e_p-3v_p(D).
\end{equation}
If $e_p>0$ and just one summand is nonzero, we say that the valuations are \emph{concentrated} at $p$. Changing $\PP$ merely permutes these values. We call $\delta_p$ the \emph{deficit}. When it is positive, the direct correction that multiplies the heavy output by $D^3\alpha/m$ may fail to be integral. Put
\begin{equation}\label{eq:UV}
 U=\prod_{p\mid m}p^{\lceil(d-1)e_p/(3d)\rceil},\qquad
 V=\prod_{p\mid m}p^{\lceil e_p/3\rceil},\qquad W=\frac{m}{\gcd(m,D^3)} .
\end{equation}
The prime factorization of $W$ records precisely the positive deficits. If $V\mid D$, the direct correction always works.

\begin{thm}[Denominators, normal closure and minimum width]\label{t:main}
For \eqref{eq:family} assume $(m,H)=1$. Every feasible denominator is divisible by $U$, and
\begin{equation}\label{eq:slice}
      \allD(X,Y)\cap H\N=HU\N .
\end{equation}
Now suppose $HU\mid D$. Then $\mu(D)\le d|G|$. Suppose further that the valuations are concentrated at some $p\mid W$. Write $n=|G|=[M:\Q]$. Every witness satisfies $s_i(K)\ge n$ at each site. The minimum width is governed by the following alternatives.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $G$ acts on $\om$ with a $d$-cycle, then $\mu(D)=n$.
\item Suppose $d$ is even and $G$ has no $d$-cycle. If its action on $\om$ admits a regular subgroup isomorphic to $\mathrm{C}_2\times \mathrm{C}_{d/2}$, then $\mu(D)=3n/2$. In this case $4\mid d$.
\item In all remaining cases $\mu(D)\ge 2n$. If some element acts on $\om$ as two cycles of equal length, then $\mu(D)=2n$.
\end{enumerate}
An action is free if every point stabilizer is trivial. It is regular if it is free and transitive. In particular, $\mu(D)=d$ if and only if $E/\Q$ is cyclic. The minimum for a cubic field is $3$ or $6$ according as the field is normal or nonnormal.
\end{thm}

For the natural action of $\mathfrak S_d$ the minimum is $d!$. In its natural action $\mathfrak A_4$ contains a regular Klein four group, giving width $18$.
In $\mathfrak A_6$ a six-cycle would be odd, and a regular subgroup of type $\mathrm{C}_2\times \mathrm{C}_3$ would contain a six-cycle. Since $(123)(456)$ is even, case (iii) gives width $720$. All three examples assume the denominator and concentration hypotheses of the theorem. \corref{c:small} covers every prime degree and twice every prime degree.

\subsection{The mechanism and further results}

Over $M$ the primitive idempotents of the common center of $K$ index its primitive summands $K_z$. Write $S$ for this index set. The Galois group acts both on the embeddings $\om$ and on the summands $S$. The latter can have several orbits. For a set $Z$ of orbit representatives, $gG_z\mapsto gz$ gives $S\simeq\coprod_{z\in Z}G/G_z$, so $|S|=\sum_{z\in Z}[G:G_z]$. Each conversion gives labeled directed edges between these summands. Every edge satisfies a difference inequality in every valuation row above a good prime.
Fix a prime ideal above a good prime with concentration and a positive deficit. Along each heavy edge whose target embedding differs from the unique embedding of positive valuation, the corresponding potential strictly increases. An ordinary edge may be a loop.
At a summand maximizing the potential, the outgoing heavy edges must therefore choose the same target embedding for every source embedding. Equivariance and a drift estimate along closed walks then force the stabilizer of this summand to fix every embedding. Its stabilizer is therefore trivial. This single Galois orbit contributes $|G|$ summands to $S$, and hence at least $|G|$ dimensions at each site.

\sect{s:matching} proves an equivariant matching criterion for direct sums of equal length. For sufficiency, the absence of positive closed walks gives integer potentials. Clearing denominators in the inverse evaluation matrix then lets us restrict rational maps to lattices.
In \sect{s:rigidity} we show under these local hypotheses that if one free orbit exhausts $S$, the action on $\om$ contains a $d$-cycle. In the absence of such a cycle, a cycle in the graph of Galois orbits forces $|S|\ge3|G|/2$. \sect{s:den} completes the proof of \thref{t:main} and uses descent of idempotents in integral centers over local rings to determine all denominators under additional hypotheses.
\sect{s:cost} treats case (i) with concentration at every positive deficit, deriving divisibility bounds in all orders and the order of growth of the height.
\sect{s:common} shows that for tasks from one $\beta$ the minimum common width is $[M:\Q]d^{s-1}$ under the hypotheses there, including strict separation of the weights. For instance, two nonnormal cubic tasks requiring width six separately require width eighteen together. \sect{s:examples} gives explicit witnesses in cubic and quartic fields.

\subsection{Related work}

Strassen's asymptotic spectrum treats tensor restriction together with direct sum and tensor product \cite{strassen}.
The preprint on arithmetic tensor geometry (ATG) studies asymptotic conversion costs with two kinds of error \cite{openaiATG2026}. The simultaneous adelic comparison theorem gives a uniform comparison at the finite places \cite{adelic}. Here the three maps are integral after scaling, the source and target each occur once, and the error is zero. We track the common denominator and the size of the auxiliary tensor returned entry by entry.

Catalytic conversion has been studied in entanglement theory and in ordered commutative monoids \cite{jp,chen,fritz2017}. In the majorization model for bipartite pure states, Daftuar and Klimesh showed that there is in general no uniform bound on catalyst dimension \cite{daftuar}.
Fritz compared powers and catalysts for stochastic orders \cite{fritz2024}. For pure stabilizer states in the given group bases, Diao gives a fixed three-register circuit of party-local Clifford operations that returns a copy of the state as catalyst \cite[Thm.~3.1]{diao}. Our width problem fixes the denominator and requires an integer catalyst. We ask which constraints hold for every witness of minimum format.
In a different direction, Bhargava related orbits of nondegenerate integer cubes to oriented quadratic rings and balanced triples of ideals \cite[Thm.~11]{bhargava}. Here the site maps need not be unimodular, and the auxiliary format is unknown.

For integral restrictions of diagonal tensors of order three, Alasmari proves a local--global criterion with $r\ge2$ target terms and at least $2r-1$ nonzero source terms \cite[Thm.~1.1]{alasmari}. An integral restriction exists if and only if at every prime there is an injection from target terms to source terms with source valuation at most the corresponding target valuation. The injection may vary with the prime. Equal lengths fall outside this sufficiency range since $r<2r-1$.
For \eqref{eq:general} the effective dimensions after splitting agree, forcing a bijection on primitive summands. For a fixed task the same $G$-equivariant bijection must pass the test at every relevant prime ideal not dividing $H$. Under the stated denominator hypotheses, \thref{t:matching} reconstructs an integral catalyst from these simultaneous tests.

\section{Equivariant matchings and integral realization}\label{s:matching}

Allow finitely many tasks to share $K$. Each task $a$ has data as in \eqref{eq:general}, with weights $x^a,y^a$, index set $B_a$ and denominator $D_a$. The field and order are fixed.
Let $\Sigma$ consist of the prime ideals of $M$ above the prime divisors of any $|N_{E/\Q}(x^a_j)|$. In this section we use the integer-valued valuation $\ord_\PP$, so $\ord_\PP(\PP)=1$. Write $e(\PP/p)=\ord_\PP(p)$ for the ramification index. The normalization in \sect{s:intro} is $v_\PP=\ord_\PP/e(\PP/p)$.

Start with an abstract nonempty finite $G$-set $S$ of states. In the necessity argument a state will index a primitive summand of $K$ over $M$. For each task choose a single $G$-equivariant permutation
\begin{equation}\label{eq:match}
 \pi_a:B_a\times\om\times S\longrightarrow B_a\times\om\times S,\qquad
       (j,\tau,z)\longmapsto(k,\nu,z').
\end{equation}
The action of $G$ on $B_a$ is trivial. Each source triple defines an edge $z\to z'$. Retain loops and parallel edges, and combine all tasks in one graph. At each finite place $\PP$ give the edge weight
\begin{equation}\label{eq:weight}
 w_\PP(z\to z')=\ord_\PP(\tau x^a_j)-\ord_\PP(\nu y^a_k)-3\ord_\PP(D_a).
\end{equation}
The edge label includes $a,j,\tau,k,\nu$. A closed walk is a directed walk of positive length with the same initial and final vertex. It may repeat vertices and edges and mix tasks.
If $\PP\notin\Sigma$, then $\prod_{\tau\in\om}\tau(x^a_j)=N_{E/\Q}(x^a_j)$ is a unit at $\PP$. Its factors are integral, hence units. Since $y^a_k,D_a$ are integral, all edge weights there are nonpositive. It suffices to test $\Sigma$.

\begin{thm}[Equivariant matching criterion]\label{t:matching}
Suppose that for every $a,j$ we have
\begin{equation}\label{eq:splitcond}
          H\mid D_a,\qquad \gcd(H,|N_{E/\Q}(x^a_j)|)=1 .
\end{equation}
For an integer $L\ge1$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a shared integer catalyst of effective dimension at most $L$ at some site.
\item There is a set $S$ with $1\le |S|\le L$, an action of $G$ and a family of equivariant permutations \eqref{eq:match} such that at every $\PP\in\Sigma$ each closed walk has nonpositive total weight.
\item There is a shared $n\times n\times n$ integer catalyst of effective dimension $n\le L$ at all three sites.
\end{enumerate}
Without \eqref{eq:splitcond}, \textup{(i)} still implies the variant of \textup{(ii)} testing only $\PP\in\Sigma$ with $\PP\nmid H$.
\end{thm}

The set $S$ and the permutations are chosen before testing the prime ideals. Only the weights depend on the place. Enlarging the other two sites arbitrarily cannot lower the threshold at one site. Given $G$, its action on the embeddings and the valuation tables, \textup{(ii)} is a finite test. For each cardinality enumerate homomorphisms $G\to\mathfrak S_n$ and equivariant permutations. For \eqref{eq:weight} it suffices to test simple directed cycles, including loops. No prior bound on the coefficients of the catalyst is needed.

\subsection{Extracting one matching from the tensor}

Over a field $F$ define the support of $K$ at site $i$ to be the column space $U_i$ of the flattening at site $i$. Then $K$ belongs to $U_1\otimes U_2\otimes U_3$ and has \emph{full support} on these spaces.
If an endomorphism of $U_i$, say $a_i$, acts at site $i$ and sends $K$ to zero, then $a_i=0$. Denote the action at that site alone by $a_i^{[i]}$. Define the \emph{common center} by
\begin{equation}\label{eq:numbered-display-matching-01}
 \CC_F(K)=\{(a_1,a_2,a_3): a_i\in\operatorname{End}_F(U_i),\
       a_1^{[1]}K=a_2^{[2]}K=a_3^{[3]}K\}.
\end{equation}
We use \emph{center} for this common action on the supports. In the bilinear convention it is the centroid, with the input actions transposed in coefficient coordinates. For the connection with direct sums see \cite{centers2023}. We give the argument since we shall also need it on lattices.

\begin{lem}[Primitive decomposition]\label{l:primitive}
The common center is a finite-dimensional commutative algebra. Its formation commutes with extension of the ground field. Its primitive idempotents form a complete orthogonal system $S$. An idempotent is primitive if it is nonzero and cannot be expressed as a sum of two orthogonal nonzero idempotents.
They split the three sites simultaneously into a direct sum $K=\bigoplus_{z\in S}K_z$, each summand having nonzero support at every site. Thus $|S|\le\min_i\dim U_i$. The center of a direct sum of full-support tensors is the product of their centers.
\end{lem}
\begin{proof}
Take $a,b$ in the center and distinct $i,j,k$. Move $b$ to site $j$ and then $a$ to site $k$ to obtain
\begin{equation}\label{eq:numbered-display-matching-02}
 (a_i b_i)^{[i]}K=a_i^{[i]}b_j^{[j]}K=b_j^{[j]}a_k^{[k]}K .
\end{equation}
Since $b_j^{[j]}a_k^{[k]}K=a_k^{[k]}b_i^{[i]}K=b_i^{[i]}a_i^{[i]}K$, full support gives $a_ib_i=b_ia_i$. Moreover,
\begin{equation}\label{eq:numbered-display-matching-03}
 a_i^{[i]}b_j^{[j]}K=b_j^{[j]}a_i^{[i]}K=b_j^{[j]}a_j^{[j]}K
  =(a_jb_j)^{[j]}K,
\end{equation}
so the sitewise product lies in the center.
The assertion on field extension follows from the defining linear equations. In a finite-dimensional commutative algebra, successive orthogonal splittings of $1$ terminate by dimension.
Multiplying two primitive decompositions together proves uniqueness. Moving the idempotents between sites kills the mixed terms. Each primitive idempotent projects nontrivially at every site, since otherwise full support would make the idempotent zero.
For a primitive projection $e_z$ the support of $K_z=e_{z,i}^{[i]}K$ at site $i$ is precisely $e_{z,i}U_i$, since left multiplication takes the column space of the flattening at $i$ to its image.
For a direct sum the block projections are central, so every element of the center acts blockwise. Conversely, elements of the individual centers act independently.
\end{proof}

\begin{lem}[Matching primitive summands]\label{l:block}
For any shared witness let $S$ be the set of primitive idempotents of $\CC_M(K)$, identifying $z$ with the summand $K_z$. For $g\in G$ the action on coefficients sends $K_z$ to $K_{gz}$. The witness induces permutations \eqref{eq:match}.
In the original ambient coordinates of $K_z$ put $c_\PP(z)=\min\ord_\PP((K_z)_{uvw})$, assigning valuation $+\infty$ to zero. At every $\PP\nmid H$ each edge satisfies
\begin{equation}\label{eq:potential}
             c_\PP(z')-c_\PP(z)\ \ge\ w_\PP(z\to z').
\end{equation}
\end{lem}
\begin{proof}
Suppress the task index. Use $P$ to identify $E\otimes_\Q M$ with $M^\om$. On the three tensor sites the changes of coordinates are $P^{-\mathrm T},P^{-\mathrm T},P$, because the first two record input coefficients. The source becomes the direct sum over $(j,\tau)$ of $\tau(x_j)K$, and similarly for the target.
These changes and their inverses are integral at $\PP\nmid H$. At each site the source and target supports have the same dimension $|B|d\,s_i(K)$. By \eqref{eq:exact} the image of the source support contains the target support, so restriction gives an isomorphism.

These isomorphisms conjugate the common centers. By \lemref{l:primitive} the primitive idempotents on both sides are indexed by $B\times\om\times S$, since nonzero scalar multiplication preserves the center.
Thus one permutation works at all three sites. Put $U_g e_\tau=e_{g\tau}$. Since $g(P)=U_g^{-1}P$ and $U_g$ is a permutation matrix, $g(P^{-\mathrm T})=U_g^{-1}P^{-\mathrm T}$. In split coordinates the original Galois action at every site is therefore coefficientwise action followed by $U_g$. The original site matrices are rational, so their transforms commute with this semilinear action.
The labels of the primitive projections change from $(j,\tau,z)$ to $(j,g\tau,gz)$. The permutation is thus equivariant and independent of the prime ideal.
Explicitly, suppose $u$ corresponds to $u'=\pi_a u$. Write $e_u,e'_{u'}$ for the two primitive projections and $\widetilde F_i$ for the transformed site maps. On the source support we have $\widetilde F_i e_{u,i}=e'_{u',i}\widetilde F_i$.
Apply $e_{u,i}$ at one source site and then the three maps. The result is the target tensor scaled by $D^3$ and projected by $e'_{u',i}$ at the same site.

Conjugacy sends the three supports of each primitive source summand to the corresponding target supports. In each transformed site matrix take the ambient block from $(j,\tau)$ to $(k,\nu)$ and call it $L_i$. The intertwining of the projections gives
\begin{equation}\label{eq:numbered-display-matching-04}
  (\otimes_i L_i)\bigl(\tau(x_j)K_z\bigr)=D^3\nu(y_k)K_{z'} .
\end{equation}
We have merely taken target coordinates of a tensor already projected. Neither the primitive projections nor the inverses on the supports need be integral. Since the $L_i$ are integral here, the minimum coefficient valuation cannot decrease. Rearrangement gives \eqref{eq:potential}.
\end{proof}

Summing \eqref{eq:potential} along a closed walk cancels the potentials and proves necessity in \thref{t:matching}. The same $K$ gives the same potentials for all tasks, which explains the need to test mixed walks.

\subsection{From closed walks to lattices}

\begin{lem}[Integer potentials]\label{l:path}
Under \textup{(ii)} of \thref{t:matching} there are nonnegative integers $c_\PP(z)$ satisfying \eqref{eq:potential} and $c_{g\PP}(gz)=c_\PP(z)$.
\end{lem}
\begin{proof}
Let $n=|S|$. For fixed $\PP$ set $f_0(z)=0$ and define
\begin{equation}\label{eq:numbered-display-matching-05}
 f_{k+1}(z)=\max\bigl(\{f_k(z)\}\cup
       \{f_k(u)+w_\PP(e): e:u\to z\}\bigr).
\end{equation}
By induction $f_k(z)$ is the greatest weight of a walk ending at $z$ of length at most $k$, with arbitrary starting vertex.
Deleting the part between two visits to a vertex cannot decrease the weight. Hence $f_{n-1}$ gives the maximum over all lengths. In particular $f_n=f_{n-1}$. With $c_\PP=f_{n-1}$ the recursion gives nonnegativity and \eqref{eq:potential}.
For $g\in G$, applying $g$ edge by edge is a bijection of walks, and $w_{g\PP}(ge)=w_\PP(e)$. Thus $c_{g\PP}(gz)=c_\PP(z)$.
Conversely, $f_n=f_{n-1}$ gives the potential inequalities, whose sum around each closed walk forces nonpositive weight. This gives a finite test at each place. See also the path criterion for difference constraints in \cite[\S24.4]{clrs}.
\end{proof}

\begin{proof}[\normalfont\bfseries Sufficiency in \thref{t:matching}]
Use the potentials of \lemref{l:path} and extend them by zero outside $\Sigma$. Consider the algebra with pointwise multiplication and its order
\begin{equation}\label{eq:numbered-display-matching-06}
 A_S=(M^S)^G,\qquad O_S=(\OO_M^S)^G .
\end{equation}
Invariance means $u_{gz}=g(u_z)$. Choose a representative $z$ in each Galois orbit. Its coordinate is arbitrary in $M^{G_z}$, and equivariance determines the rest. Thus $A_S$ is a product of number fields of total degree $|S|$, and $O_S$ is the product of their rings of integers. This is the algebra form of the finite étale correspondence, restricted to algebras split by $M$ \cite[Lem.~58.2.2]{stacks}.
Define
\begin{equation}\label{eq:lattice}
 \Lambda=\{u\in A_S:\ord_\PP(u_z)\ge-c_\PP(z)\ \text{for every finite }\PP\text{ and every }z\}.
\end{equation}
For a rational prime $p$ set $m_p=\max_{\PP\mid p,\ z\in S}c_\PP(z)$ and put $b=\prod_p p^{m_p}$, with only finitely many nontrivial factors. Since $\ord_\PP(p)\ge1$, we have $O_S\subseteq\Lambda\subseteq b^{-1}O_S$.
The ultrametric inequality makes $\Lambda$ an additive subgroup, and $O_S\Lambda\subseteq\Lambda$. Thus $\Lambda$ is a free abelian group of rank $|S|$.
Choose integral bases of $O_S$ and $\Lambda$, and take $K$ to be the coefficient tensor of multiplication $O_S\times O_S\to\Lambda$. Both lattices span $A_S$ over the rationals. Fixing either input at the identity makes the map from the other input to the output the identity. All three flattenings therefore have full rank.

We need to clear the splitting denominator of $R$ just once per map. For $J=O_S$ or $\Lambda$, let $L_J$ be the lattice of equivariant arrays satisfying
\begin{equation}\label{eq:numbered-display-matching-07}
 t_{g\tau,gz}=g(t_{\tau,z}),\qquad
 \ord_\PP(t_{\tau,z})\ge -c^J_\PP(z),\qquad
 c^{O_S}=0,\quad c^\Lambda=c .
\end{equation}
The coordinates lie in $M$, and the inequalities hold at every finite place. Define $\Phi_J:R\otimes_\Z J\to L_J$ by $t_{\tau,z}=\tau(r)u_z$ on pure tensors. This map is injective and satisfies
\begin{equation}\label{eq:sandwich}
 H L_J\ \subseteq\ \Phi_J(R\otimes J)\ \subseteq\ L_J .
\end{equation}
Write an element of $R\otimes J$ uniquely as $\sum_a b_a\otimes u_a$. Its image has coordinates $t_{\tau,z}=\sum_a\tau(b_a)u_{a,z}$, which satisfy the equivariance and valuation conditions. For each $z$, invertibility of $P$ gives injectivity.
Conversely, given $t\in L_J$, set
\begin{equation}\label{eq:numbered-display-matching-08}
 u_{a,z}=\sum_{\tau\in\om}H\tau(b^a)t_{\tau,z}.
\end{equation}
By \eqref{eq:H} each term has valuation at least $-c^J_\PP(z)$. In $u_{a,gz}$ reindex the sum by $g\tau$ to get $u_{a,gz}=g(u_{a,z})$, so $u_a\in J$. Since $P(HP^{-1})=HI$, we have $\Phi_J(\sum_a b_a\otimes u_a)=Ht$. This requires no division by stabilizer orders or orbit sizes.

For one task write $D=Hq$. With $i=(j,\tau,z)$ and $\pi i=(k,\nu,z')$ put $X_i=\tau(x_j)$ and $Y_{\pi i}=\nu(y_k)$, and define
\begin{equation}\label{eq:ratio}
 r_i=q^3Y_{\pi i}/X_i,\qquad
 (P_{\rm in}u)_i=H u_{\pi i},\qquad (Qv)_{\pi i}=H r_i v_i .
\end{equation}
Here $P_{\rm in}$ acts backwards on both inputs and $Q$ forwards on the output. Equivariance of $\pi$ and the identity $r_{gi}=g(r_i)$ ensure that both maps preserve equivariance.
On $\Sigma$, the integer $H$ is a unit, so \eqref{eq:potential} yields $\ord_\PP r_i\ge c_\PP(z)-c_\PP(z')$. Elsewhere $X_i$ is a unit, $q,Y_{\pi i}$ are integral and both potentials vanish, giving the same inequality.
Thus for output arrays $\ord_\PP(r_i v_i)\ge c_\PP(z)-c_\PP(z')-c_\PP(z)=-c_\PP(z')$. This proves that $Q$ maps $L_\Lambda^B$ into $H L_\Lambda^B$.
Likewise $P_{\rm in}$ maps $L_{O_S}^B$ into $H L_{O_S}^B$. By \eqref{eq:sandwich} both maps restrict to integral endomorphisms of the corresponding original lattices.

In $\Phi$ coordinates the source bilinear map is $f_X(u,v)_i=X_i u_i v_i$, as one sees by expanding pure tensors. The same holds for the target $f_Y$. Now
\begin{equation}\label{eq:numbered-display-matching-09}
 [Q f_X(P_{\rm in}u,P_{\rm in}v)]_{\pi i}
 =H r_i X_i(Hu_{\pi i})(Hv_{\pi i})
 = D^3Y_{\pi i}u_{\pi i}v_{\pi i}.
\end{equation}
By injectivity of $\Phi_\Lambda$ this identity holds in the original output lattice. Transposing the two input matrices gives \eqref{eq:exact}. All tasks use the same two lattices and bases, proving \textup{(ii)} implies \textup{(iii)}. Finally \textup{(iii)} implies \textup{(i)} directly.
\end{proof}

\begin{rem}[A closed walk missed by separate tests]
Take $E=\Q(\mathrm i)$, $R=\Z[\mathrm i]$, $H=2$ and $\beta=2+\mathrm i$. Consider the two tasks in \eqref{eq:family} with $k=1,2$, $\alpha_k=\beta^{6k}$, $m_k=5^{6k}$ and $D_k=2\cdot5^k$.
Put $S=G=\{1,\sigma\}$ with $\sigma$ complex conjugation. In the construction of \propref{p:upper} below, take $Tz=z\sigma$ and $\lambda(z)=z$.
At $\PP=(2+\mathrm i)$ the heavy edges leaving $1$ and $\sigma$ have weights $-3k$ and $3k$ respectively. The weights interchange at the other place. Ordinary edges are loops of nonpositive weight.
The tasks pass separately. Yet the heavy edge from $1$ for the first task and the return edge for the second give a mixed walk of weight $3$.
In fact no matchings work simultaneously on two points. Fix a heavy source embedding for each task. A heavy loop would be positive somewhere, so the successor map must interchange the points. Each target embedding must occur once, since otherwise the two-cycle would be positive somewhere.
At $\PP$ the absolute difference of the two potentials would have to equal both $3$ and $6$. This is impossible. The minimum common width is four by \thref{t:joint}.
\end{rem}

\section{Galois-orbit rigidity and cyclic obstructions}\label{s:rigidity}

Return to \eqref{eq:family}. We work at a good prime $p$, specifying concentration and the sign of the deficit where needed. We need neither $H\mid D$ nor complete splitting of $p$ in $E$. In fact any positive number of ordinary blocks is allowed, provided the target has as many blocks as the source.

\subsection{Finite drift}

\begin{lem}[Finite drift]\label{l:drift}
Let $T:S\to S$ be a self-map of a nonempty finite set and $\ell:S\to I$ a labeling by a finite set. Suppose real vectors satisfy the coordinatewise inequalities
\begin{equation}\label{eq:numbered-display-rigidity-01}
 \mathbf c(Tz)-\mathbf c(z)\ge \mathbf u-\mathbf v_{\ell(z)}.
\end{equation}
Then some simple cycle of $T$ has label counts $a_\tau\in\Z_{\ge0}$ satisfying
\begin{equation}\label{eq:kappa}
      1\le n=\sum_{\tau\in I}a_\tau\le |S|,\qquad
      \sum_{\tau\in I}a_\tau\mathbf v_\tau\ge n\mathbf u .
\end{equation}
In any coordinate attaining equality in the second inequality, equality holds at each step of the selected cycle.
\end{lem}
\begin{proof}
Iterate $T$ until the first repetition and take the simple cycle between the repeated visits. Count labels and sum along this cycle. Each slack is nonnegative, so zero total slack forces zero slack at each step.
\end{proof}

Fix $\PP\mid p$ and write $v=v_\PP$, $e=e_p$, $\rho=v_p(D)$ and $\delta=e-3\rho$.
From \lemref{l:block} take $S$ and fix one source embedding in the heavy block. For each $z$ write $Tz$ for its matched target state and $\ell(z)$ for the target embedding. We do not assume $T$ equivariant or injective.
For $g\in G$ set $c_g(z)=\min v(g(K_z)_{uvw})$. Since $gK_z=K_{gz}$, we have $c_g(z)=c_1(gz)$. The same edges satisfy all valuation rows
\begin{equation}\label{eq:rows}
 c_g(Tz)-c_g(z)\ge\delta-v(g\ell(z)(\alpha)),\qquad g\in G.
\end{equation}
Indeed, at $g^{-1}\PP$ apply \eqref{eq:potential} and divide by the ramification index.

Substitute $\mathbf u(g)=\delta$ and $\mathbf v_\tau(g)=v(g\tau(\alpha))$ in \eqref{eq:kappa}. Dropping the restriction $n\le|S|$, denote the least positive $n$ by $\kappa_p$, with value $\infty$ if there is no solution. This lower bound uses only $d$ nonnegative integer variables. We may concatenate the rows for several good primes because the successors and labels are unchanged.

\begin{prop}[A local necessary condition]\label{p:budget}
For every witness and good prime $p$,
\begin{equation}\label{eq:budget}
           s_i(K)\ge |S|\ge \kappa_p,\qquad 3d\rho\ge(d-1)e.
\end{equation}
Under concentration,
\begin{equation}\label{eq:numbered-display-rigidity-02}
 \kappa_p=
 \begin{cases}
 \infty & \delta> e/d,\\
 d & 0<\delta\le e/d,\\
 1 & \delta\le0.
 \end{cases}
\end{equation}
\end{prop}
\begin{proof}
The first bound follows from \lemref{l:primitive} and \lemref{l:drift}. For every $\tau$, transitivity gives $\sum_g v(g\tau(\alpha))=|G|e/d$. Summing \eqref{eq:kappa} over $g$ yields $e/d\ge\delta$.
Under concentration take the unique $\tau_*$ with $v(\tau_*\alpha)=e$. Each $\tau$ can be sent by some $g$ to $\tau_*$, so the conditions reduce to $e a_\tau\ge n\delta$. A positive deficit requires each label at least once, and if $\delta\le e/d$ one occurrence of each suffices. For $\delta\le0$ a single occurrence of any label suffices.
\end{proof}

\subsection{The stabilizer of a maximizer}

We continue to assume only that $p$ is good, without imposing $H\mid D$. Now vary the heavy source embedding, retaining for each $\eta\in\om$ its successor $T_\eta$ and target embedding $\ell_\eta$. Equivariance gives, for $g\in G$,
\begin{equation}\label{eq:family-equivariance}
       T_{g\eta}(gz)=gT_\eta(z),\qquad
       \ell_{g\eta}(gz)=g\ell_\eta(z).
\end{equation}
For each fixed source embedding \eqref{eq:rows} holds with the same potentials.

\begin{thm}[A free Galois orbit and recovery of the center]\label{t:rigid}
Suppose the valuations are concentrated at a good prime $p$ with $\delta_p>0$. Put $n=|G|$. For every witness the set $S$ of primitive summands contains a free $G$-orbit. Thus
\begin{equation}\label{eq:numbered-display-rigidity-03}
                        s_i(K)\ge |S|\ge n\qquad(1\le i\le3).
\end{equation}
If $|S|=n$, then $G$ acts on $\om$ with a $d$-cycle, and all heavy edges have the common successor rule \eqref{eq:common-successor} below.
If one effective dimension equals $n$, then $\CC_\Q(K)\simeq M$ and each effective dimension is a multiple of $n$.
If all three equal $n$, then $K$ on its supports is rationally equivalent to the multiplication tensor of $M$.
\end{thm}
\begin{proof}
Fix $\PP\mid p$. Let $\tau_*$ be the unique embedding of positive valuation. Maximize $c_1(z)$ over states $z$.
For every source embedding $\eta$, the inequality $\ell_\eta(z)\ne\tau_*$ would force $c_1(T_\eta(z))>c_1(z)$. Thus $\ell_\eta(z)=\tau_*$. If $h\in G_z$, then by \eqref{eq:family-equivariance} we have $h\tau_*=\ell_{h\eta}(z)=\tau_*$.
Now fix the source embedding $\tau_*$. Start at $z$ and iterate $T_{\tau_*}$. By the same equivariance, every state and every target label along this sequence is fixed by $h$.
This sequence eventually enters a cycle. If some $\tau$ were missing from the cycle, choose $g$ with $g\tau=\tau_*$. Then in \eqref{eq:rows} row $g$ would increase by at least $\delta_p$ at each step around the cycle. Hence $h$ fixes all embeddings. Their images generate $M$, so $h=1$. The orbit--stabilizer formula now gives $|Gz|=[G:G_z]=n$, and \lemref{l:primitive} proves the lower bound.

Suppose $|S|=n$. Then this one free orbit exhausts $S$. Index all states by $g\mapsto gz$ and write $T_\eta(z)=a_\eta z$.
By \eqref{eq:family-equivariance} the heavy source with embedding $g\eta$ and state $gz$ is matched to target embedding $g\tau_*$ and state $g a_\eta z$. Put $J=G_{\tau_*}$ and $F(g)=c_1(gz)$. For every $\eta$ we have
\begin{equation}\label{eq:numbered-display-rigidity-04}
         F(g a_\eta)\ge F(g)+\delta_p \qquad(g\notin J).
\end{equation}
Here the heavy source embedding may vary with $g$. On right cosets $Jg\in J\backslash G$ put $\overline F(Jg)=|J|^{-1}\sum_{u\in J}F(ug)$.
Right multiplication by $a_\eta$ induces a permutation of these cosets. Except when leaving $J$, the value of $\overline F$ strictly increases. Every cycle must therefore pass through $J$, so there is only one cycle.
Under $Jg\mapsto g^{-1}\tau_*$ this permutation is the action of $a_\eta^{-1}$ on the embeddings. Hence $a_\eta$ is a $d$-cycle.
Starting at the successor of $J$ and following the cycle back to $J$, the values of $\overline F$ strictly increase. This strict ordering determines the cyclic permutation uniquely. Thus all $a_\eta$ act identically on $\om$. Faithfulness makes all $a_\eta$ equal to one element $a$, and $a$ has order $d$.
Replacing $g\eta$ by an arbitrary source embedding $\nu$, we get
\begin{equation}\label{eq:common-successor}
          T_\nu(gz)=ga z,\qquad \ell_\nu(gz)=g\tau_*
                 \qquad(g\in G,\ \nu\in\om).
\end{equation}
The outer target block may still depend on $g,\nu$.

If one effective dimension is $n$ then $|S|=n$. That site is a sum of $n$ primitive lines. The center acts faithfully there, preserves each line and contains all coordinate projections. Thus $\CC_M(K)\simeq M^S$.
The Galois group permutes the projections and acts on coefficients. Since $S$ is a single free Galois orbit, an invariant is determined by its value at $z$. An invariant is obtained by assigning to $z$ an arbitrary $u\in M$ and to $gz$ the value $g(u)$. This gives $\CC_\Q(K)\simeq M$.
Each support is an $M$-vector space. If all have dimension one over this field, choose an $M$-basis on each dual support. Balancing over the center puts the trilinear form in the shape $\lambda(xyz)$. By nondegeneracy of the trace pairing, write $\lambda(t)=\Tr_{M/\Q}(\xi t)$ with $\xi\ne0$. Absorb $\xi$ at one site and identify $M$ with its rational dual by the trace pairing. This gives the multiplication tensor.
\end{proof}

\begin{prop}[Cyclic and cubic fields]\label{p:s3}
Under the local hypotheses of \thref{t:rigid}, if some effective dimension is $d$, then $M=E$ and $G$ is cyclic.
If $d=3$ and $E/\Q$ is nonnormal, every effective dimension is at least six.
\end{prop}
\begin{proof}
Transitivity gives $n\ge d$. If some effective dimension is $d$ then $n=d$, so $M=E$. Now $G$ contains an element of order $d$ and is cyclic. The normal closure of a nonnormal cubic field has group $\mathfrak S_3$, so $n=6$.
\end{proof}

In the equality case $|S|=n$, when $n=d$, we have $J=1$ and the ordering function $\overline F$ is just $F$. If $d\delta_p=e_p$, summing around the cycle makes each increasing step exactly $\delta_p$. When $d\delta_p<e_p$ the steps may differ.
When $n>d$ the averages order only the cosets. Primitive summands within one coset may cancel on addition, so we shall need a bound for whole groups of coordinates.

\subsection{The gap in the absence of a full cycle}

Continue with a good prime at which the valuations are concentrated and assume $\delta>0$. Call the edges from the heavy block, over all source embeddings, \emph{heavy edges}. Their labels are the target embeddings. The \emph{orbit graph} has one vertex for each Galois orbit in $S$ and retains the heavy edges between the corresponding vertices. Write $b(g)$ for the number of cycles of $g$ on $\om$, counting fixed points.

\begin{lem}[Orbit cycles and a harmonic lower bound]\label{l:orbitcycle}
Each $G_z$ acts freely on $\om$. If the orbit graph contains a simple directed cycle of length $r$, possibly a loop, then
\begin{equation}\label{eq:numbered-display-rigidity-05}
 r\ge \min_{g\in G}b(g),\qquad
 |S|\ge |G|\sum_{j=1}^{r}\frac1j.
\end{equation}
\end{lem}
\begin{proof}
Every closed walk of heavy edges uses all embedding labels. Otherwise choose $g$ taking a missing label to $\tau_*$. In \eqref{eq:rows} row $g$ increases strictly along the walk. The heavy source embedding may change at every step.
If $u\in G_z$ fixes a source embedding, iterate the heavy edges for this embedding. By \eqref{eq:family-equivariance}, the element $u$ fixes all states and labels visited. The sequence enters a closed walk, so $u$ fixes every embedding and $u=1$.

Lift the orbit cycle from any representative $z$, translating each next edge to start at the current state. If the lift ends at $gz$, translate the whole segment by $1,g,\ldots,g^{\operatorname{ord}(g)-1}$ and concatenate the translates to close the walk. The $r$ labels in the first segment have $\langle g\rangle$-orbits covering $\om$. Thus $b(g)\le r$.
Define a vector and its order statistics by
\begin{equation}\label{eq:numbered-display-rigidity-06}
 R_z(\tau)=\frac{1}{|\{g:g\tau=\tau_*\}|}
               \sum_{g:\,g\tau=\tau_*} c_1(gz),
 \qquad r_1(z)\le\cdots\le r_d(z).
\end{equation}
Here $r_j$ is the entry of $R_z$ of rank $j$ in increasing order, with multiplicity. A change of variable gives $R_{hz}(\tau)=R_z(h^{-1}\tau)$, so the $r_j$ are constant on each orbit. For a heavy edge with label $\lambda$, say $z\to z'$, we have
\begin{equation}\label{eq:orbit-rise}
 R_{z'}(\tau)-R_z(\tau)\ge\delta-e\mathbf 1_{\tau=\lambda}.
\end{equation}

Let $m'$ be the multiplicity of the largest coordinate of $R_z$ on an orbit of the cycle. After any $1\le j<m'$ steps forward, some originally maximal coordinate has not served as a label and has therefore increased strictly.
A complete turn returns us to the same orbit. Hence $m'\le r$, and the next $m'-1$ orbits have strictly larger maxima. In decreasing order of maxima, the orbit in position $j$ thus has multiplicity at most $j$.
Its stabilizer preserves the maximizing positions and acts freely on them. Its order therefore divides their number. The orbit in position $j$ has size at least $|G|/j$. Summing proves the claim.
\end{proof}

\begin{thm}[The width gap without a full cycle]\label{t:orbitGap}
Under the good-prime, concentration and positive-deficit hypotheses of this subsection, if $G$ acts on $\om$ without a $d$-cycle, then every witness satisfies $|S|\ge3|G|/2$.
If moreover $|S|<2|G|$, then $4\mid d$ and $G$ has a regular subgroup on $\om$ of type $\mathrm{C}_2\times \mathrm{C}_{d/2}$. If one effective dimension equals $3|G|/2$, then for the involution $a$ generating the order-two stabilizer in the proof we have $\CC_\Q(K)\simeq M\times M^{\langle a\rangle}$.
\end{thm}
\begin{proof}
By \lemref{l:orbitcycle} the orbit graph has no loops. Each vertex has an outgoing edge, so there is a simple directed cycle. On any edge of this cycle, if $r_j(z')\le r_j(z)$ then
\begin{equation}\label{eq:orbit-cut}
 |G_z|\mid(j-1),\qquad |G_{z'}|\mid j.
\end{equation}
Indeed, by \eqref{eq:orbit-rise} at most one coordinate fails to increase along a heavy edge. If $j>1$ and $r_{j-1}(z)=r_j(z)$, at least $d-j+2$ source coordinates are at least $r_j(z)$, so at least $d-j+1$ target coordinates strictly exceed $r_j(z)$, a contradiction.
Similarly, if $j<d$ and $r_j(z')=r_{j+1}(z')$, at least $j$ source coordinates are strictly below $r_j(z')$, again impossible. Thus the smallest $j-1$ source positions and the smallest $j$ target positions form stabilizer-invariant sets. Freeness gives \eqref{eq:orbit-cut}, allowing the empty and full sets.

On this simple cycle the order statistics return to their starting values. Take a nonincreasing step for $j=2$ and one for $j=d-1$. For the first step the source stabilizer is trivial and the target stabilizer has order dividing $\gcd(2,d)$. For the second the source stabilizer has order dividing $\gcd(d-2,d)$ and the target stabilizer is trivial.
If $|S|<2|G|$ there is at most one free orbit. The other endpoint of each step must therefore have stabilizer of order $2$. There is at most one such orbit, since otherwise the combined size would reach $2|G|$. Thus the unique free orbit on this simple cycle has the same predecessor and successor. The cycle has length two and $|S|\ge3|G|/2$.

By equivariance take consecutive heavy edges $y\to x\to by$ with $G_y=\langle a\rangle$ of order $2$ and $G_x=1$. Denote their labels by $\lambda,\nu$. Then
\begin{equation}\label{eq:numbered-display-rigidity-07}
 R_y(b^{-1}\tau)-R_y(\tau)
 \ge 2\delta-e(\mathbf 1_{\tau=\lambda}+\mathbf 1_{\tau=\nu}).
\end{equation}
Every cycle of $b$ on $\om$ contains at least one exceptional label. Since there is no $d$-cycle, there are exactly two cycles with one exception each. On each cycle the values of $R_y$ are distinct.
Following $b^{-1}$ visits them in increasing order and then returns to the first. On the other hand $R_y(a\tau)=R_y(\tau)$. Since $a$ has no fixed points, $a$ pairs equal values across the two cycles. Thus both cycles have length $d/2$ and $a$ preserves the successor determined by the ordering.
Faithfulness gives $ab=ba$ and shows that $b$ has order $d/2$. Since $a$ interchanges the cycles, $a\notin\langle b\rangle$. The group generated by the two elements has order $d$ and acts transitively, hence regularly.
If $d/2$ were odd, $ab$ would have order $d$ in this regular group, contrary to the absence of a $d$-cycle.

If one effective dimension equals $3|G|/2$, the two Galois orbits exhaust $S$. Each primitive summand occupies one dimension there. As in \thref{t:rigid} the rational center is $(M^S)^G$. Evaluation at $x,y$ gives $M^{G_x}\times M^{G_y}=M\times M^{\langle a\rangle}$.
\end{proof}

\section{Feasible denominators}\label{s:den}

\subsection{Traversing the embeddings}

\begin{prop}[A traversal construction]\label{p:upper}
Assume $(m,H)=1$ and $HU\mid D$. Then \eqref{eq:family} has a witness of dimension $d|G|$ at every site. If $G$ acts on $\om$ with a $d$-cycle, the dimension can be reduced to $|G|$ at every site.
\end{prop}
\begin{proof}
First take $S=G\times\Z/d\Z$ with $G$ acting on the first coordinate by left multiplication. Enumerate $\om=\{\tau_0,\ldots,\tau_{d-1}\}$. Use the equivariant permutation $T(g,i)=(g,i+1)$ and the equivariant label $\lambda(g,i)=g\tau_i$. Each $T$-cycle visits every label in $\om$ once.
If $h\in G$ acts on $\om$ as a $d$-cycle, take instead $S=G$, $T(g)=gh$ and $\lambda(g)=g\tau_0$. Since $G$ acts faithfully on $\om$, the order of $h$ is exactly $d$, giving the same property.

We complete the successor rule to \eqref{eq:match}. For $z\in S$ write $g$ for its group coordinate. Number the target blocks by $r=0,\ldots,d-1$. Send the heavy term with embedding $g\tau_r$ and state $z$ to block $r$, embedding $\lambda(z)$ and state $Tz$.
At each target state $z$, the unused embeddings in each target block are $\om\setminus\{\lambda(T^{-1}z)\}$. Delete the one used embedding from the ordered list $g\tau_0,\ldots,g\tau_{d-1}$ and assign those remaining in order to the $d-1$ ordinary blocks. Send the ordinary term with embedding $g\tau_r$ and state $z$ to target block $r$ with its assigned embedding and unchanged state $z$.
Fix a target state $z$ and block $r$. For target embedding $\lambda(T^{-1}z)$ the unique preimage is in the heavy block at $T^{-1}z$, with embedding of index $r$ in that state's enumeration. Otherwise the position in the shortened list determines the ordinary block uniquely, with source state $z$ and source embedding $g\tau_r$. This is a bijection. Left multiplication by $G$ transports the list and the deleted entry together, preserving all indices. Hence the bijection is equivariant.

At $\PP\mid p$ ordinary edges are loops of nonpositive weight. All heavy edges leaving $z$ have the same weight. Normalizing by $v(p)=1$, the total weight around each heavy cycle is
\begin{equation}\label{eq:numbered-display-denominators-01}
       d(e_p-3v_p(D))-\sum_{\tau\in\om}v(\tau\alpha)=(d-1)e_p-3d v_p(D)\le0 .
\end{equation}
After removing the ordinary loops, a closed walk consists of repetitions of such a cycle, possibly none. Apply \thref{t:matching}.
\end{proof}

\begin{prop}[A construction with two Galois orbits]\label{p:pairUpper}
Suppose $(m,H)=1$, $HU\mid D$ and $d=2r$. If $G$ has a regular subgroup on $\om$ of the form $\langle a\rangle\times\langle b\rangle$, where $a$ has order $2$ and $b$ has order $r$, then \eqref{eq:family} admits a witness of dimension $3|G|/2$ at each site. No concentration hypothesis is needed.
\end{prop}
\begin{proof}
Fix $\tau_0\in\om$ and set $J=\langle a\rangle$. Every embedding has a unique expression $a^\varepsilon b^j\tau_0$, where $\varepsilon\in\{0,1\}$ and $j\in\Z/r\Z$. Take the disjoint union of two orbits
\begin{equation}\label{eq:numbered-display-denominators-02}
 S=\{X_g:g\in G\}\ \sqcup\ \{Y_{gJ}:gJ\in G/J\},
\end{equation}
with the left multiplication action. The stabilizers at $X_1$ and $Y_J$ are $1$ and $J$. The two orbits have sizes $|G|$ and $|G|/2$, as in the equality case of \thref{t:orbitGap}. Index the outer blocks by $B=\{0,1\}\times\Z/r\Z$ and designate $j_*=(0,-1)$ as heavy. The map $\varphi(\varepsilon,k)=a^\varepsilon b^{k+1}\tau_0$ is a bijection from $B$ to $\om$ with $\varphi(j_*)=\tau_0$.

At $X_g$, for $s,t\in B$, set
\begin{equation}\label{eq:numbered-display-denominators-03}
 (s,g\varphi(t),X_g)\longmapsto
 \begin{cases}
  (t,ga\tau_0,Y_{gbJ}),&s=j_*,\\
  (t,g\varphi(s),X_g),&s\ne j_*.
 \end{cases}
\end{equation}
At $Y_{gJ}$ each source embedding is uniquely $u b^j\tau_0$ with $u\in gJ$ and $j\in\Z/r\Z$. Set
\begin{equation}\label{eq:numbered-display-denominators-04}
 ((\varepsilon,k),u b^j\tau_0,Y_{gJ})\longmapsto
 \begin{cases}
  ((\varepsilon,j),u\tau_0,X_u),&k=-1,\\
  ((\varepsilon,j),u b^k\tau_0,Y_{gJ}),&k\ne-1.
 \end{cases}
\end{equation}
The rules are independent of the coset representative and equivariant because left multiplication preserves the indices.
Fix a target block. At $X_g$ the ordinary loops fill each embedding except $g\tau_0$ exactly once. The embedding $g\tau_0$ comes from the first case at $Y_{gJ}$, with $\varepsilon,j$ determined by the target block.
At $Y_{gJ}$ the loops leave precisely $g b^{-1}\tau_0$ and $ga b^{-1}\tau_0$ unfilled. The heavy edges from $X_{ga b^{-1}}$ and $X_{g b^{-1}}$ fill these once each, respectively, since $ab=ba$. Thus we have a permutation.

We now give integer vectors valid at all places. Write $\mathbf e_\lambda$ for the coordinate vector of embedding $\lambda$ and $\mathbf 1$ for the all-ones vector. Use the action $(gR)(\tau)=R(g^{-1}\tau)$. Put
\begin{equation}\label{eq:numbered-display-denominators-05}
 R_{Y_J}(a^\varepsilon b^j\tau_0)=d-1-2j\quad(0\le j<r),\qquad
 R_{X_1}=R_{Y_J}+\mathbf 1-d\mathbf e_{\tau_0},\qquad R_{gz}=gR_z.
\end{equation}
Since $R_{Y_J}$ is fixed by $J$, the extension is well defined. All entries are nonnegative, with $R_{X_1}(\tau_0)=0$. The cyclic shift by $b$ in the two columns gives
\begin{equation}\label{eq:numbered-display-denominators-06}
 R_{Y_{bJ}}-R_{Y_J}
   =2\mathbf 1-d(\mathbf e_{\tau_0}+\mathbf e_{a\tau_0}),
 \qquad R_{Y_{bJ}}-R_{X_1}=\mathbf 1-d\mathbf e_{a\tau_0}.
\end{equation}
Thus for every heavy edge $z\to z'$ with target embedding $\lambda$ we have $R_{z'}-R_z=\mathbf 1-d\mathbf e_\lambda$. The ordinary block leaving the $Y$-orbit with index $(1,-1)$ satisfies the same vector identity. All remaining ordinary edges are loops.

For each finite place $\PP$ write $E_\PP=\ord_\PP(m)$ and $\rho_\PP=\ord_\PP(D)$, and put
\begin{equation}\label{eq:numbered-display-denominators-07}
 q_\PP(z)=\frac1d\sum_{\tau\in\om}R_z(\tau)\ord_\PP(\tau\alpha).
\end{equation}
Since $U\mid D$, we have $3d\rho_\PP\ge(d-1)E_\PP$. Each heavy edge therefore satisfies
\begin{equation}\label{eq:numbered-display-denominators-08}
 q_\PP(z')-q_\PP(z)
 =E_\PP/d-\ord_\PP(\lambda\alpha)
 \ge E_\PP-3\rho_\PP-\ord_\PP(\lambda\alpha).
\end{equation}
For the ordinary block $(1,-1)$ leaving the $Y$-orbit the weight is smaller by $E_\PP\ge0$. Ordinary loops have nonpositive weight. Thus all edges satisfy the potential inequality.
Since the weights are integers, taking $c_\PP(z)=\lfloor q_\PP(z)\rfloor$ preserves the inequality. By $\ord_{g\PP}(g u)=\ord_\PP(u)$ these potentials are equivariant, and they vanish outside $\Sigma$. Now $|S|=|G|+|G|/2$, so \thref{t:matching} gives the result.
\end{proof}

\begin{cor}[Two cycles of equal length]\label{c:twoCycles}
Suppose $(m,H)=1$, $HU\mid D$ and $d=2r$. If some $h\in G$ acts on $\om$ as exactly two cycles of length $r$, there is a witness of dimension $2|G|$ at each site.
\end{cor}
\begin{proof}
Choose representatives $\nu_0,\nu_1$ of the two cycles. Take $S=G\times\{0,1\}$ with $T(g,0)=(g,1)$, $T(g,1)=(gh,0)$ and $\lambda(g,i)=g\nu_i$.
The permutation $T$ and the labeling $\lambda$ are equivariant. Since $G$ acts faithfully on $\om$, the order of $h$ is $r$. Each $T$-cycle has length $2r=d$ and visits each embedding in $\om$ once. Complete the permutation using the group coordinate as in \propref{p:upper}. Ordinary loops have nonpositive weight and every heavy cycle has nonpositive total weight.
\end{proof}

\begin{proof}[\normalfont\bfseries Proof of \thref{t:main}]
By \propref{p:budget} and $(m,H)=1$ we have $U\mid D$. Combining this with \propref{p:upper} gives \eqref{eq:slice}.
Take $p\mid W$ with concentration. Since $(m,H)=1$, the prime $p$ is good, and its deficit is positive. Thus \thref{t:rigid} gives the lower bound $|G|$ and a necessary condition for equality. Conversely, \propref{p:upper} constructs a witness attaining the bound when a full cycle exists.
In the absence of a $d$-cycle, \thref{t:orbitGap} and \propref{p:pairUpper} settle case (ii), and \corref{c:twoCycles} gives the stated upper bound in case (iii). Finally \propref{p:s3} gives the assertions on cyclic and cubic fields.
\end{proof}

\begin{cor}[Prime degree and twice prime degree]\label{c:small}
In \thref{t:main} assume $(m,H)=1$, $HU\mid D$ and concentration at some $p\mid W$. Put $n=|G|$. If $d$ is prime or $d$ is twice a prime, Table~\ref{tab:small} exhausts the possibilities. Together with \thref{t:main} this covers degrees two through seven.
\begin{table}[H]
\centering
\small
\caption{Minimum width in small degrees, with $n=[M:\Q]$}\label{tab:small}
\begin{tabular}{@{}lll@{}}
\toprule
Degree & Action on embeddings & $\mu(D)$\\
\midrule
Prime & Arbitrary & $n$\\
$2\ell$, $\ell$ prime & Has a $d$-cycle & $n$\\
$4$ & No four-cycle & $3n/2$\\
$2\ell$, $\ell$ an odd prime & No $d$-cycle & $2n$\\
\bottomrule
\end{tabular}
\end{table}
\end{cor}
\begin{proof}
If $d$ is prime, then $d\mid n$, so by Cauchy's theorem $G$ contains an element of order $d$. It acts on $\om$ as a $d$-cycle. Now assume $d=2\ell$ with no $d$-cycle. Take a Sylow $\ell$-subgroup $P_0$. For any $\tau\in\om$ we have
\begin{equation}\label{eq:numbered-display-denominators-09}
 |P_0\tau|=[P_0:P_0\cap G_\tau]\ \ge\ \ell^{v_\ell(d)},
\end{equation}
since $|G_\tau|=n/d$.
If $\ell=2$, then $P_0$ is transitive. It is a $2$-group on four letters without a four-cycle, so every nonidentity element is an involution. It is thus abelian. A faithful transitive abelian action is regular, so $P_0\simeq \mathrm{C}_2^2$.
For $\ell$ an odd prime we have $\ell^2>2\ell$, so $P_0$ has two orbits of size $\ell$. The kernels of the two actions are proper subgroups and cannot cover the group. One element outside both kernels acts on each orbit as a nontrivial permutation of $\ell$-power order, hence an $\ell$-cycle. Now $4\nmid d$, and \thref{t:main} applies.
\end{proof}

For example, the quartic groups $\mathrm{C}_4,\mathrm{C}_2^2,D_8,\mathfrak A_4,\mathfrak S_4$ give widths $4,6,8,18,24$ respectively. Here $D_8$ is the symmetry group of the square, of order eight.

\begin{cor}[The gcd of denominators and computation of the width]\label{c:effective}
If $(m,H)=1$, then $\gcd\allD(X,Y)=U$. Under this hypothesis, when $H\mid D$ a finite test determines $\mu(D)$ exactly.
\end{cor}
\begin{proof}
Both $V$ and $HU$ are feasible and $\gcd(V,HU)=U$. When $H\mid D$, test $U\mid D$ first. If it holds, run through $1\le L\le d|G|$ using \thref{t:matching}.
\end{proof}

\subsection{The scalar case}

A separate divisibility condition allows arbitrary mixing of outer blocks by the site maps. For $a\in R\setminus\{0\}$ put $h_p(a)=\max\{j\ge0:a\in p^j R\}$. The first assertion below allows any nonzero rational integers as source weights.

\begin{lem}[Scalar witnesses]\label{l:scalar}
Suppose the source weights are nonzero rational integers and all target weights equal $\alpha$. If \eqref{eq:general} admits conversion at denominator $D$ without a catalyst, then for each source weight $w$ we have $D^3\alpha/w\in\OO_E$.
For \eqref{eq:family}, if $(m,H)=1$, then
\begin{equation}\label{eq:scalar}
 \mu(D)=1\quad\Longleftrightarrow\quad V_0\mid D,\qquad
 V_0=\prod_{p\mid m}p^{\lceil(e_p-h_p(\alpha))/3\rceil}.
\end{equation}
\end{lem}
\begin{proof}
In the algebra $A_0=E^B$ denote the weight vectors by $x,y$. By full support the input maps $P_1,P_2$ and the output map $Q$ are invertible over the rationals and satisfy
\begin{equation}\label{eq:numbered-display-denominators-10}
             Q(xP_1(u)P_2(v))=D^3yuv .
\end{equation}
Put $a=P_1(1)$ and $b=P_2(1)$. Setting either argument equal to the identity shows that $a,b$ are units in $A_0$ and that $\varphi=a^{-1}P_1=b^{-1}P_2$. Comparing outputs for $(u,v)$ and $(uv,1)$ gives $\varphi(u)\varphi(v)=\varphi(uv)$. Thus $\varphi$ is a unital algebra automorphism.
In $Q(xab\,\varphi(t))=D^3yt$ take $t=\varphi^{-1}((xab)^{-1})$ to obtain
\begin{equation}\label{eq:numbered-display-denominators-11}
                 D^3y=Q(1)\,\varphi^{-1}(xab).
\end{equation}
The elements $a,b,Q(1)$ lie in $R^B$. An automorphism permutes the components and acts within them by field automorphisms, so every coordinate of $\varphi^{-1}(ab)$ is an algebraic integer. For each source weight $w\in\Z\setminus\{0\}$ take the corresponding coordinate in $\varphi^{-1}(x)$ to get $D^3\alpha/w\in\OO_E$. We do not need $\varphi$ to preserve $R^B$.

In \eqref{eq:family} take $w=m$. By $(m,H)=1$, the integer $m$ is coprime to $[\OO_E:R]$ since the square of this index divides $|\disc R|$. Thus $D^3\alpha/m\in R[1/m]\cap\OO_E=R$.
Testing coordinates in the fixed integral basis gives precisely $V_0\mid D$. Conversely multiply the heavy output by $D^3\alpha/m$ and the ordinary outputs by $D^3\alpha$.
\end{proof}

\subsection{When a prime is missing from the denominator}

At certain primes dividing the discriminant, the reduction of the order is local with residue field $\F_\ell$. If $\ell\nmid mD$, the integer maps cannot split a multiplication block arbitrarily. We transfer this restriction to other primes.
A related standard fact is that quotienting by a locally nilpotent ideal preserves idempotents \cite{idempotents}. We also need to identify the integral center and prove descent by comparing the images in two tensor factors. Write $\Z_{(\ell)}$ for localization at $\ell$ and $R_{(\ell)}=R\otimes\Z_{(\ell)}$.

\begin{lem}[Descent of idempotents in the integral center]\label{l:localcenter}
Let $L=\Z_{(\ell)}$, $R'=R_{(\ell)}$ and suppose $R/\ell R$ is local with residue field $\F_\ell$. Suppose $K$ has full rational support on three finite free $L$-modules. Let $B$ be the integral center (integral centroid), the ring of elements of its rational common center preserving the three lattices.
Then the corresponding integral center of $A\tens K$ is $R'\otimes_L B$, and every idempotent in it belongs to $1\otimes B$.
\end{lem}
\begin{proof}
Write $U_i$ for the support lattices. The ring $B$ is a submodule of $\prod_i\operatorname{End}_L(U_i)$, hence finite free over the principal ideal domain $L$. Clearing a common denominator of the three matrices gives $B\otimes_L\Q=\CC_\Q(K)$.
Denote by $M_a$ the matrix of multiplication by $a$. An element $a\in R'$ acts at the three sites by $M_a^{\mathrm T},M_a^{\mathrm T},M_a$. Tensoring sitewise with $B$ gives central elements. Rationalize and extend scalars to $M$.
Under $E\otimes_\Q M\simeq M^\om$ the resulting map is $M^\om\otimes_M\CC_M(K)\simeq\prod_{\tau\in\om}\CC_M(K)$, whose right side is the entire center by \lemref{l:primitive}. This proves existence and uniqueness of the rational representation.
If $\sum_i b_i\otimes u_i$ preserves the three lattices, read the block column corresponding to $1$ at the output and the block row corresponding to $1$ at both inputs. Since $M_{b_i}(1)=b_i$, these give the three integral matrices of each $u_i$. Thus $u_i\in B$.

Set $C=R'\otimes_L R'\otimes_L B$. Write $j_1,j_2$ for the two inclusions of $R'$ into $C$.
Each maximal ideal $\mathfrak n$ contracts in $L$ to $\ell L$ since $C$ is finite over $L$, hence integral, and $L$ is local.
Thus the composites of $j_1,j_2$ with the projection to the field $C/\mathfrak n$ factor through $R'/\ell R'$. The maximal ideal of this finite-dimensional local algebra is nilpotent, so both maps factor through its residue field $\F_\ell$. There they are determined by the structure map from $L$ and hence agree.

For an idempotent in $R'\otimes_L B$, say $f$, form its two images in $C$ by placing $R'$ in the first and second factors, respectively. Call these images $f_1,f_2$.
By the preceding paragraph $f_1-f_2$ lies in every maximal ideal of $C$, as does $z=f_1(1-f_2)=f_1(f_1-f_2)$. Thus $1-z$ is a unit. Since $z(1-z)=0$, we obtain $z=0$. Interchanging the indices gives $f_1=f_2$. This is also the injectivity of idempotents under quotient by an ideal contained in the Jacobson radical; see \cite{zariskiidempotents}.
On the first $R'$ factor extract the coefficient of the basis element $1$ by the $L$-linear functional $\lambda$. This gives $f=1\otimes(\lambda\otimes\mathrm{id}_B)(f)$. The same functional gives a left inverse to $b\mapsto1\otimes b$, so the idempotent in $B$ is unique.
\end{proof}

\begin{prop}[Divisibility from a missing local factor]\label{p:missing}
Suppose $\ell\nmid mD$ and $R/\ell R$ is local with residue field $\F_\ell$. If \eqref{eq:family} has a witness, then for every $p\mid m$,
\begin{equation}\label{eq:miss}
                     e_p\le 3v_p(D)+h_p(\alpha).
\end{equation}
This holds for any number of ordinary blocks.
\end{prop}
\begin{proof}
At each site intersect the rational support with the original integer lattice. The quotient is torsion-free and finitely generated over $\Z$. The intersection is therefore a saturated direct summand. A unimodular change of basis puts it in the first coordinates. On either side the support is the tensor product of the base space with the auxiliary support. The site maps carry the rational supports isomorphically to one another, so the restrictions are still integer matrices. Work on these support lattices.

Over $L=\Z_{(\ell)}$ the elements $m,D$ and the matrix $M_\alpha$ are invertible, the last because $\det M_\alpha=m$. Thus over $L$ an invertible change of output alone identifies the tensors $X\tens K$ and $D^3(Y\tens K)$. In each flattening, invertibility in both directions preserves the ideal of minors of full row size. This ideal is nonzero by full rational support.
The witness multiplies this flattening on the left by $F_i$ and on the right by the transpose of the tensor product of the other two matrices. By Cauchy--Binet the resulting ideal of full-row minors lies in $\det(F_i)$ times the original ideal. Denote this nonzero original ideal by $\mathfrak a$. Thus
$\mathfrak a\subseteq\det(F_i)\mathfrak a\subseteq\mathfrak a$. In the discrete valuation ring $L$, the nonzero ideal $\mathfrak a$ is principal. Writing $\mathfrak a=uL$ and cancelling $u\ne0$ gives $L=\det(F_i)L$, which shows that each $\det(F_i)$ is a unit.

The restricted site matrices and their inverses therefore preserve the corresponding local lattices. Conjugation carries each integral central triple to a lattice-preserving central triple on the target. The inverse conjugation does the same in reverse, identifying the integral centers. Nonzero scalar multiplication preserves the rational center, and the output twist commutes with every $M_a$. Thus each block has integral center as in \lemref{l:localcenter}. The block projections are integral, so direct sums again give products of centers.
Split the identity of $B$ into orthogonal primitive idempotents. The rational ranks at the sites bound the process. By descent, $b\mapsto1\otimes b$ bijects the idempotents, preserving and reflecting orthogonality. Thus a primitive summand for the integral center is specified by an outer block and a primitive projection of $B$.

Let $J$ denote the summand of $K$ cut out by such a projection, recording rational coordinates in the original support lattices. For fixed $p\mid m$ maximize the minimum coordinate valuation $c_p(J)$ over $J$.
The witness matches $mA\tens J$ in the heavy block to some $D^3C_\alpha\tens J'$. Let $L_i$ be the block of the integer matrix at site $i$ from the heavy block to this outer target block on the support lattices. Intertwining of central projections with the site isomorphisms gives
\begin{equation}\label{eq:numbered-display-denominators-12}
 (L_1\otimes L_2\otimes L_3)(mA\tens J)
              =D^3 C_\alpha\tens J'.
\end{equation}
First cut out $J$ over the rationals, then read off the relevant outer block coordinates. The $L_i$ contain no projections cutting out $J,J'$ and are therefore integral at $p$. Minimum coordinate valuations add under tensor products and cannot decrease under integer matrices. Hence
\begin{equation}\label{eq:numbered-display-denominators-13}
 e_p+c_p(J)\le 3v_p(D)+h_p(\alpha)+c_p(J').
\end{equation}
Here $A$ has content one, and the minimum coordinate valuation of $C_\alpha$ is exactly $h_p(\alpha)$ since evaluation at $(1,1)$ gives $\alpha$. Maximality yields \eqref{eq:miss}. The projections need only be integral at $\ell$. Any denominators at $p$ are already included in $c_p$.
\end{proof}

\begin{thm}[All feasible denominators]\label{t:full}
Suppose $(m,H)=1$, $H$ is squarefree and for each $\ell\mid H$ the ring $R/\ell R$ is local with residue field $\F_\ell$. Using \eqref{eq:scalar} to define $V_0$, the feasible denominators are precisely
\begin{equation}\label{eq:full}
                    \allD(X,Y)=V_0\N\ \cup\ HU\N .
\end{equation}
\end{thm}
\begin{proof}
If $H\nmid D$, since $H$ is squarefree some $\ell\mid H$ satisfies $\ell\nmid D$. By \propref{p:missing} we get $V_0\mid D$. Conversely \lemref{l:scalar} gives feasibility of every multiple of $V_0$. The remaining case follows from \eqref{eq:slice}.
\end{proof}

If for every $p\mid m$ we have $\alpha\notin pR$, then $V_0=V$. The examples in \sect{s:examples} show that the gcd of the feasible denominators need not itself be feasible. Squarefreeness was used only to find a prime missing altogether. For $H$ divisible by a higher prime power, \propref{p:missing} still applies but may miss intermediate exponents.

\section{Determinantal divisors and height in minimum format}\label{s:cost}

For an integer tensor $K$ let $\Delta_{i,r}(K)$ be the nonnegative gcd of the minors of the flattening at site $i$ of order $r$, and set $\Delta_{i,0}=1$. Up to the rank of the flattening, successive ratios are the nonzero Smith invariant factors \cite[Thm.~2.4]{stanley2016}.
Unimodular changes of basis at the three sites preserve these numbers. Let $\|K\|_\infty$ be the largest absolute coefficient. In this section write $n=|G|$ and $f=n/d=[M:E]$. For $n\times n\times n$ witnesses, when they exist, let $C(D)$ denote the minimum of $\|K\|_\infty$. For $0\le r\le n$ write
\begin{equation}\label{eq:repeated-profile}
        r=qf+t,\qquad 0\le t<f,\qquad
        L_f(r)=f\binom q2+qt=\sum_{u=0}^{r-1}\left\lfloor\frac{u}{f}\right\rfloor .
\end{equation}

\begin{thm}[Determinantal divisibility and height]\label{t:cost}
In \eqref{eq:family} suppose $G$ acts on $\om$ with a $d$-cycle. Assume $(m,H)=1$, $HU\mid D$, $W>1$ and concentration at every $p\mid W$. Then $\mu(D)=n$, and every $n\times n\times n$ witness satisfies
\begin{equation}\label{eq:divisors}
        W^{L_f(r)}\mid\Delta_{i,r}(K),\qquad
        \Delta_{i,r}(K)>0\qquad(1\le i\le3,\ 1\le r\le n).
\end{equation}
There exists one $K$ for which every determinantal divisor equals the corresponding power of $W$. For such a witness the Smith invariant factors at each site are $1,W,\ldots,W^{d-1}$, each repeated $f$ times.
Moreover, for the field $M$ there is a constant $B_M$ depending only on it such that
\begin{equation}\label{eq:height}
       n^{-1/2}W^{(d-1)/2}\le C(D)\le B_M W^{(d-1)/2}.
\end{equation}
The upper bound can be realized by a witness attaining all the determinantal bounds simultaneously.
\end{thm}

Height counts only the coefficients of the catalyst. It excludes the site matrices. When $E/\Q$ is cyclic we have $n=d$, $f=1$ and $L_1(r)=\binom r2$. For a nonnormal cubic field $n=6$, and the simultaneously attainable Smith sequence is $1,1,W,W,W^2,W^2$. The theorem does not assert that all witnesses of minimum format have the same Smith sequence.

\subsection{Summing over right cosets before taking valuations}

By \thref{t:rigid} and \propref{p:upper}, $\mu(D)=n$. Take any $n\times n\times n$ witness. Each effective dimension is $n$ and $|S|=n$, so each $K_z$ is a pure tensor. Fix $p\mid W$ and $\PP\mid p$. Put $v=v_\PP$, $e=e_p$ and $b=\delta_p=v_p(W)>0$.
Since $p\nmid H$, the matrix $P$ is invertible modulo $\PP$. Inertia acts trivially modulo $\PP$ on the entries of $P$ and permutes its rows. The rows are distinct, so inertia fixes $\om$ pointwise and is trivial by faithfulness. In particular $p$ is unramified in $M$ and $v=\ord_\PP$.

Use \eqref{eq:common-successor} to choose $z,\tau_*,a$, and put $J=G_{\tau_*}$, so $|J|=f$. In the free orbit $g\mapsto gz$, the $J$-orbits correspond to right cosets $Jg$. Order the $d$ right cosets and the corresponding sums as follows.
\begin{equation}\label{eq:numbered-display-cost-01}
       A_j=Ja^{j+1},\qquad Z_j=\sum_{g\in A_j}K_{gz},\qquad
       0\le j<d .
\end{equation}
Then $A_{d-1}=J$. Each $Z_j$ is nonzero and has flattening rank at most $f$ at each site. Let $b_j$ be the minimum valuation of $Z_j$ in the original auxiliary coordinates. We prove directly that
\begin{equation}\label{eq:group-rise}
             b_0\ge0,\qquad b_{j+1}\ge b_j+b\quad(0\le j<d-1).
\end{equation}
We require no distinctness of the minimum valuations of the individual $K_{gz}$ in a group.

Fix a heavy source embedding $\eta$. For $g\in A_j$ write $k(g)$ for the target block. The target embedding is $g\tau_*$ and the target state is $ga z$.
In each split ambient site matrix take the block from the heavy block with embedding $\eta$ to target block $k$ with embedding $\nu$, denoting it by $L_{i,k,\nu}$. These blocks are integral at $\PP$. Apply the witness to the entire group $mZ_j$ at the chosen source embedding and read the target coordinates $(k,\nu)$. The primitive matching gives
\begin{equation}\label{eq:group-block}
  (\otimes_i L_{i,k,\nu})(mZ_j)=D^3\nu(\alpha)
       \sum_{\substack{g\in A_j\\ k(g)=k,\ g\tau_*=\nu}} K_{ga z}.
\end{equation}
Indeed, each primitive source summand maps entirely into its matched target summand. Reading the outer block and embedding coordinates removes the other terms. Both sides retain the original auxiliary coordinates. The site matrices contain no inserted primitive projections.

For $j<d-1$ we have $g\notin J$ and hence $g\tau_*\ne\tau_*$. In \eqref{eq:group-block}, for all $k$ and $\nu\ne\tau_*$, multiply each output by the local unit $\nu(\alpha)^{-1}$ and sum the blocks in the same auxiliary coordinates. Since $g\mapsto ga$ bijects $A_j$ with $A_{j+1}$, the right side becomes exactly $D^3 Z_{j+1}$.
Each coordinate on the left has valuation at least $e+b_j$, so $3v_p(D)+b_{j+1}\ge e+b_j$. This gives the successive inequalities.
Now $Z_0$ is the unique group of lowest valuation. Where it attains $b_0$ all other groups have strictly higher valuation, so $K=\sum_j Z_j$ has valuation exactly $b_0$ there. Integrality of $K$ gives $b_0\ge0$.

\subsection{Divisibility for arbitrary witnesses of minimum format}

Take any minor of order $r$ in any flattening. Expand by multilinearity in the columns using $K=\sum_j Z_j$. A term taking more columns from one $Z_j$ than its rank bound $f$ vanishes. In any remaining term each column from $Z_j$ contributes valuation at least $jb$.
By \eqref{eq:group-rise} the total valuation is at least the smallest sum from $0,b,\ldots,(d-1)b$ using each value at most $f$ times and taking $r$ terms, namely $bL_f(r)$. The original minor is an integer, so applying this at every $p\mid W$ gives the divisibility in \eqref{eq:divisors}. Full row rank gives positivity.
For a nonzero minor of order $n$, Hadamard's inequality gives
\begin{equation}\label{eq:numbered-display-cost-02}
               W^{f\binom d2}\le n^{n/2}\|K\|_\infty^n .
\end{equation}
Since $f\binom d2=n(d-1)/2$, this proves the lower bound in \eqref{eq:height}.

\subsection{Two lattices in the normal closure}

In \propref{p:upper} choose a $d$-cycle $a$ and set $S=G$, $Tg=ga$ and $\lambda(g)=g\tau_0$. Then $A_S=M$ and $O_S=\OO_M$ with coordinates $u_g=g(u)$.
Fix $p\mid W$. For each $\PP\mid p$ let $\tau_{*,\PP}$ be the unique embedding of positive valuation and put
\begin{equation}\label{eq:numbered-display-cost-03}
             X_\PP=\{g\in G:g\tau_0=\tau_{*,\PP}\}.
\end{equation}
Each $T$-cycle meets $X_\PP$ once, so the translates $X_\PP a^{j+1}$ for $0\le j<d$ partition $G$ into $d$ sets of size $f$. In \eqref{eq:lattice} take the potentials
\begin{equation}\label{eq:steps}
       c_\PP(g)=jb\quad(g\in X_\PP a^{j+1},\ 0\le j<d),\qquad b=\delta_p .
\end{equation}
A heavy edge leaving $X_\PP$ returns from $(d-1)b$ to zero. The required inequality $-(d-1)b\ge b-e_p$ is precisely \eqref{eq:budget}. Each other heavy step increases the potential by $b$. Ordinary edges are loops of nonpositive weight.
For $p\nmid W$ take zero potentials. For any $h\in G$ we have $X_{h\PP}=hX_\PP$, so the choices are equivariant. By the integral realization in \thref{t:matching}, multiplication $\OO_M\times\OO_M\to\Lambda$ gives a witness of width $n$.

We determine the local lattices and their Smith invariants. For $u\in M$ all potential conditions follow from those at $g=1$, since
\begin{equation}\label{eq:numbered-display-cost-04}
 \ord_\PP(g(u))=\ord_{g^{-1}\PP}(u),\qquad
 c_{g^{-1}\PP}(1)=c_\PP(g).
\end{equation}
Thus $\Lambda$ is the corresponding fractional ideal. Fix $p\mid W$ and $\PP\mid p$ and let $D_\PP$ be the decomposition group. It fixes $\tau_{*,\PP}$, so each $X_\PP a^{j+1}$ is a union of right cosets $D_\PP g$.
The map $g\mapsto g^{-1}\PP$ bijects these cosets with the primes over $p$. For each $\mathfrak q\mid p$ the local degree is $[M_{\mathfrak q}:\Q_p]=|D_\PP|$, so for every $j$,
\begin{equation}\label{eq:numbered-display-cost-05}
   \sum_{\substack{\mathfrak q\mid p\\ c_{\mathfrak q}(1)=jb}}
                [M_{\mathfrak q}:\Q_p]=f.
\end{equation}
For a local degree $s$ at such a prime $\mathfrak q$, both input lattices are $\OO_{M_{\mathfrak q}}$ and the output lattice is $p^{-jb}\OO_{M_{\mathfrak q}}$, since $p$ is unramified. Use on both inputs the same basis containing $1$ over $\Z_p$, and scale it by $p^{-jb}$ on the output. The resulting tensor is the integral multiplication tensor times $p^{jb}$.
Each flattening of the original multiplication tensor contains a unit minor of order $s$. For an input flattening fix the other input at $1$. For the output flattening fix either input at $1$. Thus each site receives $s$ Smith factors equal to $p^{jb}$ up to units.
Products between distinct local factors vanish. After row and column permutations each flattening is a direct sum of these blocks with some zero columns, so each $p^{jb}$ occurs exactly $f$ times at every site.

At the other primes the lattices coincide. A common local basis containing $1$ gives a unit minor of full row size. This proves simultaneous equality for all determinantal divisors and yields
\begin{equation}\label{eq:index}
                   [\Lambda:\OO_M]=W^{f\binom d2}.
\end{equation}

\subsection{Lattice bases controlling the coefficients}

\begin{lem}[A short basis of the dual lattice]\label{l:short}
Fix for $\OO_M$ an integral basis $b=(\omega_j)_{j=1}^n$ to use at both inputs. Let $\Lambda\supseteq\OO_M$ be a full lattice stable under $\OO_M$ and put $N=[\Lambda:\OO_M]$. One can choose an integral basis of $\Lambda$ so that all coefficients of multiplication $\OO_M\times\OO_M\to\Lambda$ have absolute value at most $B_{M,b}N^{1/n}$, with $B_{M,b}$ independent of $\Lambda$.
\end{lem}
\begin{proof}
Write $J^\vee=\{x\in M:\Tr_{M/\Q}(xJ)\subseteq\Z\}$. Trace duality reverses inclusions and gives $[\OO_M^\vee:\Lambda^\vee]=N$, as is seen by taking determinants in dual bases.
In a fixed basis of $\OO_M^\vee$ the box of points with coordinates in $\{0,\ldots,\lfloor N^{1/n}\rfloor\}$ contains more than $N$ points. Two lie in the same coset. Their difference gives a nonzero $u\in\Lambda^\vee$ with coordinates of absolute value at most $N^{1/n}$.
For each $\omega_j$ in the fixed input basis we have $u\omega_j\in\Lambda^\vee$ because $\OO_M\Lambda\subseteq\Lambda$. These elements are rationally independent, with coordinates $O_{M,b}(N^{1/n})$.

They may generate only a sublattice. In these coordinates $\Lambda^\vee$ corresponds to a rational lattice containing $\Z^n$, say $\Gamma$. Such a lattice has a basis with all coordinates of absolute value at most one. Projection to the last coordinate gives a discrete subgroup containing $\Z$.
Lift its least positive generator and subtract integer vectors in the first $n-1$ directions to put the other coordinates in $[0,1)$. Apply induction to the kernel and adjoin this lift.

Returning to the fixed coordinates gives a basis of $\Lambda^\vee$, say $v_j$, still with coordinates $O_{M,b}(N^{1/n})$. Use its trace-dual basis for the output lattice $\Lambda$. The multiplication coefficients $\Tr_{M/\Q}(v_j\omega_a\omega_c)$ are fixed linear combinations of those coordinates, as required.
\end{proof}

By \eqref{eq:index} we have $[\Lambda:\OO_M]^{1/n}=W^{(d-1)/2}$. Choosing the input basis once for each $M$ and applying \lemref{l:short} proves the upper bound in \eqref{eq:height}. The output basis change preserves every determinantal divisor, completing the proof of \thref{t:cost}. The argument applies equally to nonprincipal fractional ideals.

\subsection{Infinite families of explicit parameters}

\begin{cor}[An infinite family in a cyclic field]\label{c:infinite}
Suppose $E/\Q$ is cyclic with Galois group generated by $\sigma$. Assume $R$ is stable under $\sigma$ and the entries of $HP^{-1}$ lie in $R$.
Take $\beta\in R$ with $t=N_{E/\Q}\beta>1$ and $(t,H)=1$. Suppose the conjugates $\beta_j=\sigma^j\beta$ generate $d$ pairwise comaximal principal ideals in $R$. For each $k\ge1$ put
\begin{equation}\label{eq:familyk}
 \alpha=\beta^{3dk},\qquad D=Ht^{(d-1)k},\qquad
 \gamma=\beta_0^{3k(d-1)}\prod_{j=2}^{d-1}\beta_j^{3k(j-1)} .
\end{equation}
Then $W=t^{3k}$, $\mu(D)=d$, and $C_\gamma$ attains every bound in \eqref{eq:divisors} simultaneously. Moreover $C(D)\asymp_E t^{3k(d-1)/2}$. Every such pair $E,R$ admits elements $\beta$ of unbounded norm satisfying the hypotheses.
\end{cor}
\begin{proof}
Each prime ideal above any $p\mid t$ contains exactly one $\beta_j$, since $\prod_j\beta_j=t$ and any two $\beta_j$ generate the unit ideal in $R$. This gives concentration. Also $m=t^{3dk}$, $U=t^{(d-1)k}$ and $W=t^{3k}$, so \thref{t:cost} applies.

We verify the explicit witness directly. In \propref{p:upper} take $S=G$ with $Tz=z\sigma^{-1}$ and $\lambda(z)=z$. For $0\le j<d$ let $c_j$ be the least nonnegative residue of $j-1$ modulo $d$. Then $\gamma=\prod_j\beta_j^{3kc_j}$. Read indices modulo $d$. The difference $c_{j+1}-c_j$ for $j=0$ equals $1-d$ and otherwise equals $1$. Hence
\begin{equation}\label{eq:numbered-display-cost-06}
                 \beta^{3dk}\sigma^{-1}(\gamma)=t^{3k}\gamma .
\end{equation}
Use $R$ at both catalyst inputs and $\gamma^{-1}R$ at the output. Replacing the output coordinate $u_z$ by $z(\gamma)u_z$ makes the integrality condition at all three sites membership in $R$.
For these equivariant arrays \eqref{eq:sandwich} still holds, since $R$ is stable under $G$, the entries of $HP^{-1}$ lie in $R$ and equivariant coefficients are determined at $z=1$.

Write $q=D/H$. In the new coordinates, remove the common factor $H$ from \eqref{eq:ratio}. The heavy multiplier becomes
\begin{equation}\label{eq:numbered-display-cost-07}
        \frac{q^3 z(\alpha)(Tz)(\gamma)}{m\,z(\gamma)}
        =z\!\left(\frac{\beta^{3dk}\sigma^{-1}(\gamma)}{t^{3k}\gamma}\right)=1 .
\end{equation}
Ordinary edges preserve the state and have multiplier $q^3\nu(\alpha)\in R$. Thus all three maps are integral. With output basis $\gamma^{-1}b_i$ the catalyst is exactly $C_\gamma$.
At $p\mid t$ the orders $R$ and $\OO_E$ coincide locally. The decomposition group fixes the unique embedding of positive valuation. Since $G$ acts regularly on $\om$, the decomposition group is trivial and $p$ splits completely.
The valuations of $\gamma$ in split coordinates are precisely $0,a,\ldots,(d-1)a$ with $a=3kv_p(t)$. Elsewhere $\gamma$ is a local unit since its norm is a power of $t$. The local computation following \eqref{eq:steps} gives equality for all determinantal divisors.

Finally take a generator of $E$, say $\theta\in R$. Let $l$ range over positive common multiples of $H$ and all nonzero integers $|N_{E/\Q}(\sigma^i\theta-\sigma^j\theta)|$ for $0\le i<j<d$, and set $\beta=(1+l\theta)^2$.
If a maximal ideal contains two conjugate squares it contains their respective square roots, hence the difference $l(\sigma^i\theta-\sigma^j\theta)$, but does not contain $l$. Its residue characteristic divides the norm of $\sigma^i\theta-\sigma^j\theta$, hence divides $l$, a contradiction. The norm $N_{E/\Q}(1+l\theta)$ is one modulo $l$ and is a polynomial of degree $d$, so its square is coprime to $H$ and unbounded.
\end{proof}

For every $d\ge2$ there is a cyclic field of degree $d$. Factor $d$ into pairwise coprime prime powers. For each odd prime power $\ell^a$ take the subfield of $\Q(\zeta_{\ell^{a+1}})$ of degree $\ell^a$. For the factor $2^a$ with $a>0$ take the maximal real subfield of $\Q(\zeta_{2^{a+2}})$. These cyclic fields have pairwise coprime degrees, so their compositum is cyclic \cite[Ch.~6]{milne2020}.
Varying $k$ changes the twist. Each conversion still uses a single copy.

\section{Shared exact catalysis and orbit multiplicities}\label{s:common}

Throughout this section suppose $G$ acts on $\om$ with a $d$-cycle $h$. As in \sect{s:cost} write $n=|G|$ and $f=n/d=[M:E]$. Take $\beta\in R$ with $t=N_{E/\Q}\beta>1$ and $(t,H)=1$. Assume that at every $p\mid t$ the valuations of $\beta$ are concentrated.
Use this same $\beta$ for all tasks. Given $s\ge1$ and positive integers $k_1,\ldots,k_s$, let task $j$ be the conversion in \eqref{eq:family} with
\begin{equation}\label{eq:numbered-display-common-01}
       \alpha_j=\beta^{3dk_j},\qquad m_j=t^{3dk_j},\qquad
       D_j=H t^{(d-1)k_j}.
\end{equation}
The tasks are executed separately. Each may use its own site maps, but all must return the same $K$. Write $\mu_{\mathrm{com}}$ for the minimum of $\max_i n_i$ over shared witnesses. For each task $U_j=t^{(d-1)k_j}$ and $W_j=t^{3k_j}$. Thus by \thref{t:cost} the separate minimum is $n$.

Every order contains infinitely many such $\beta$. Choose a generator of $E$, say $\theta\in R$. Let $l$ range over positive common multiples of $H$ and the nonzero integers $|N_{M/\Q}(\tau\theta-\nu\theta)|$ for $\tau\ne\nu$, and take $\beta=(1+l\theta)^2$.
A prime ideal containing both $\tau\beta,\nu\beta$ would exclude $l$ but contain $\tau\theta-\nu\theta$, hence its norm, which divides $l$. This is impossible. The norm $N_{E/\Q}(1+l\theta)$ is one modulo $l$ and its square tends to infinity with $l$, as required.

\subsection{Exact cost for separated weights}

\begin{thm}[Common width, determinantal divisors and height]\label{t:joint}
Under the standing assumptions of this section, suppose
\begin{equation}\label{eq:spacing}
            k_j>(d-1)\sum_{i<j}k_i\qquad(2\le j\le s).
\end{equation}
Then each shared witness has effective dimension at least $N=fd^s=nd^{s-1}$ at every site, and $\mu_{\mathrm{com}}=N$.
List all the integer digit sums $\sum_j u_j k_j$ with $0\le u_j<d$ in increasing order as $0=w_0<\cdots<w_{d^s-1}=L$, where $L=(d-1)\sum_j k_j$. Put
\begin{equation}\label{eq:numbered-display-common-02}
       P_f(r)=\sum_{v=0}^{r-1} w_{\lfloor v/f\rfloor}\qquad (0\le r\le N).
\end{equation}
All determinantal divisors in the following bounds are positive. The divisibility holds for every $N\times N\times N$ shared witness. The height minimum is taken over shared witnesses of this same format.
\begin{equation}\label{eq:jointcost}
 \begin{aligned}
     t^{3P_f(r)}&\mid\Delta_{i,r}(K)
                   &&(1\le i\le3,\ 1\le r\le N),\\
     \frac{t^{3L/2}}{\sqrt N}&\le \min_K\|K\|_\infty\le B_M\,t^{3L/2}.
 \end{aligned}
\end{equation}
There is one shared witness meeting the height upper bound and attaining equality in every determinantal bound. At each site its Smith invariant factors are $t^{3w_0},\ldots,t^{3w_{d^s-1}}$, each repeated $f$ times.
The constant $B_M$ depends only on the normal closure and is independent of the number of tasks. In particular, if $k_j=d^{j-1}$, then $w_u=u$, $L=d^s-1$ and $P_f(r)=L_f(r)$, using the sum in \eqref{eq:repeated-profile} to extend $L_f$ to $r=N$.
\end{thm}

\begin{proof}
\emph{A common maximizing set.}
Let $S$ be the primitive summands of a shared witness. Fix $p\mid t$ and $\PP\mid p$ and write $a=3v_p(t)$. Task $j$ has deficit $ak_j$ and norm valuation $dak_j$. All tasks have the same embedding of positive valuation $\tau_*$. Put $J=G_{\tau_*}$, so $|J|=f$.
In each task fix the heavy source embedding $\tau_*$ and denote the successor and target embedding by $T_j,\ell_j$. Both maps are $J$-equivariant. The action of $J$ on $S$ is free.
Indeed, if $u\in J$ fixes a state, iterate any $T_j$ from that state. Every state and label visited is fixed by $u$. The eventual cycle uses every label, since otherwise some row of \eqref{eq:rows} would increase around it. Hence $u$ fixes $\om$ pointwise and $u=1$.

All tasks use the same valuation rows $c_g$. Put
\begin{equation}\label{eq:numbered-display-common-03}
        B(z)=\sum_{g\in G}c_g(z),\qquad
        x(z)=\frac1f\sum_{u\in J}c_u(z).
\end{equation}
Since $c_g(vz)=c_{gv}(z)$, the function $B$ is constant on $G$-orbits and $x$ on $J$-orbits. On each edge exactly $f$ rows satisfy $g\ell_j(z)=\tau_*$. Thus the lower bounds for the increments in \eqref{eq:rows} sum to $n ak_j-fdak_j=0$.
Hence $B(T_jz)\ge B(z)$. The function $B$ has a nonempty maximizing set $S_0$, stable under $G$ and all $T_j$. On this set the nonnegative slacks of the rows sum to zero at each step. Thus every row is tight. For $u\in J$, the condition $u\ell_j(z)=\tau_*$ is equivalent to $\ell_j(z)=\tau_*$, so
\begin{equation}\label{eq:jump}
  x(T_jz)-x(z)=
   \begin{cases}
      ak_j,&\ell_j(z)\ne\tau_*,\\
      -(d-1)ak_j,&\ell_j(z)=\tau_* .
   \end{cases}
   \qquad(z\in S_0).
\end{equation}

\emph{Digit sums and stabilizer orbits.}
Let $x_0=\min_{z\in S_0}x(z)$. Starting at a minimizer we can reach, using only positive increments, all values
\begin{equation}\label{eq:digits}
         x_0+a\sum_{j=1}^s u_jk_j,\qquad u_j\in\{0,\ldots,d-1\}.
\end{equation}
Indeed, once the first $j-1$ digits have been chosen, write $u=\sum_{i<j}u_i k_i$. By $k_1>0$ and \eqref{eq:spacing} we have $u<k_j$.
Starting there, follow $T_j$. After $q$ consecutive increases with $0\le q\le d-2$, a negative increment would take $x$ down to $x_0+a(u+(q-d+1)k_j)<x_0$. Hence the first $d-1$ steps must be increases, and we can choose any digit in position $j$. The highest position at which two digit strings differ has weight greater than all possible cancellation by lower digits, so the sums are distinct.
Each value occupies at least one $J$-orbit, of size $f$. This counts states under the embedding stabilizer. A full Galois orbit can contain several such $J$-orbits. Thus
\begin{equation}\label{eq:numbered-display-common-04}
                    s_i(K)\ge |S|\ge |S_0|\ge fd^s .
\end{equation}

\emph{Content of a whole group.}
In format $N\times N\times N$ we have $S_0=S$. Each primitive summand is pure, and each value $x_0+aw$ corresponds to just one $J$-orbit $A_w$. For each digit sum $w$ put
\begin{equation}\label{eq:numbered-display-common-05}
  Z_w=\sum_{z\in A_w} K_z,\qquad
  b(w)=\min_{u,v,l}\ord_\PP((Z_w)_{uvl}).
\end{equation}
By the primitive direct sum, each $Z_w$ is nonzero with flattening ranks at most $f$. Here $x$ identifies the orbit only. The valuation $b(w)$ already accounts for any cancellation in the sum.
For any positive step in the construction of \eqref{eq:digits}, say $w\to w+k_j$, the map $T_j$ carries $A_w$ equivariantly into $A_{w+k_j}$. Its image is the entire target orbit and both orbits have $f$ points, so the restriction is bijective. The source embedding is fixed at $\tau_*$ and every target embedding in the group differs from $\tau_*$.

As in \eqref{eq:group-block}, apply the three site maps to $m_j Z_w$ in the source. Read the coordinates of each target block for embeddings $\nu\ne\tau_*$, multiply the respective outputs by the local units $\nu(\alpha_j)^{-1}$ and sum. By the bijection the result is exactly $D_j^3Z_{w+k_j}$. Since $p\nmid H$, the prime $p$ is unramified in $M$ and the split blocks are integral at $\PP$. Comparing contents gives
\begin{equation}\label{eq:numbered-display-common-06}
       b(w+k_j)\ge b(w)+ak_j,\qquad b(w)\ge b(0)+aw .
\end{equation}
The second inequality follows by summing along a path of positive increments. Thus $Z_0$ alone has the lowest valuation. Where it attains $b(0)$ the other groups cannot cancel it. Integrality of $K=\sum_w Z_w$ yields $b(0)\ge0$.

Expand a minor of order $r$ in columns by groups. Terms taking more than $f$ columns from one group vanish. The others have valuation at least $a P_f(r)$. Running through $p\mid t$ gives the divisibility in \eqref{eq:jointcost}.
Full row rank makes the determinantal divisors positive. Complementing each digit to $d-1-u_j$ sends $w$ to $L-w$, so $P_f(N)=NL/2$. Hadamard's inequality on any nonzero full-row minor gives $t^{3NL/2}\le N^{N/2}\|K\|_\infty^N$, proving the height lower bound.

\emph{A shared matching construction.}
Using all left cosets of $\langle h\rangle$, take
\begin{equation}\label{eq:numbered-display-common-07}
  S=\coprod_{C\in G/\langle h\rangle} C^s
   =\{(g,gh^{b_2},\ldots,gh^{b_s}):g\in G,\ b_j\in\Z/d\Z\}.
\end{equation}
The diagonal left action of $G$ is free. Fixing the relative exponents $(b_2,\ldots,b_s)$ gives one Galois orbit. Thus there are $d^{s-1}$ free orbits, each of size $n$, and $|S|=fd^s=N$.
For task $j$, act on the outer block, the embedding and coordinate $j$ by the matching in \sect{s:cost}. Leave the other coordinates unchanged. A heavy edge right-multiplies only coordinate $j$ by $h$. Ordinary edges fix all coordinates. The matching and its inverse preserve membership in a common left coset, so restriction gives an equivariant bijection.

For $p\mid t$ and $\PP\mid p$ use the potentials of \eqref{eq:steps} for task $j$, denoted by $c^{(j)}_\PP$, with step $ak_j$. Set
\begin{equation}\label{eq:numbered-display-common-08}
                 c_\PP(z)=\sum_{j=1}^s c^{(j)}_\PP(z_j).
\end{equation}
Use zero elsewhere. The potentials are equivariant. On each edge of task $j$ only term $j$ can change, so all inequalities \eqref{eq:potential} hold simultaneously. The sufficiency proof of \thref{t:matching} supplies a shared witness of width $N$, attaining the lower bound.

\emph{Attaining the determinantal and height bounds.}
Within each left coset $C$ the coordinates independently traverse an $h$-cycle. Thus on $C^s$ the potential takes each of $aw_0,\ldots,aw_{d^s-1}$ once. Over all states each value occurs $f$ times.
Each free $G$-orbit $O$ contributes a copy of $M$ with lattices $\OO_M$ and $\Lambda_O$. As in the local calculation of \sect{s:cost} the potential is constant on orbits of the decomposition group $D_\PP$. The corresponding local degree equals the orbit size $|D_\PP|$.
Hence the local Smith exponents at all three sites count the potentials with multiplicity over all states. This does not require $p$ to split completely in $M$. For $p\nmid t$ the lattices coincide. This gives the claimed determinantal divisors and Smith sequences.

Fix a $G$-orbit $O$. Each coordinate projection maps $O$ bijectively to $G$, so
\begin{equation}\label{eq:numbered-display-common-09}
 v_p([\Lambda_O:\OO_M])=\sum_{z\in O}c_\PP(z)
      =af\binom d2\sum_j k_j=\frac{anL}{2}\qquad(p\mid t).
\end{equation}
Thus $[\Lambda_O:\OO_M]=t^{3nL/2}$. Choose bases orbit by orbit using \lemref{l:short}. Each multiplication tensor has height at most $B_M t^{3L/2}$. Concatenating the bases gives their direct sum as the shared tensor, whose height is the largest of the individual heights. This proves the height upper bound in \eqref{eq:jointcost}.
\end{proof}

In the two cubic fields of \sect{ss:cubic}, take $\beta=3-\theta$ and $k_1=1,k_2=3$.
Here $t=29$, the valuations are concentrated at $29$, and $3>2\cdot1$ gives \eqref{eq:spacing}.
The digit sums $u_1+3u_2$ run through $0,\ldots,8$ once each.
By \thref{t:joint} the separate and shared widths are $n$ and $3n$, respectively. Thus the width rises from three to nine in the cyclic field and from six to eighteen in the nonnormal field.

\subsection{Consecutive weights in quadratic fields}

In a quadratic field there are families of distinct tasks for which the common width grows linearly with the number of tasks. Retain $\beta,t,\alpha_j,D_j$ from the beginning of this section.

\begin{prop}[Common width in a quadratic field]\label{p:jointquad}
Under the standing assumptions let $d=2$, $1=k_1<\cdots<k_s$ and $k_{j+1}\le2k_j$ for $1\le j<s$. The minimum common width is $N=2k_s$. In format $N\times N\times N$ the bounds \eqref{eq:jointcost} and simultaneous equality in the determinantal bounds still hold,
now with $w_u=u$ for $0\le u<N$, $P_1(r)=\binom r2$ and $L=N-1$. In particular, for $k_j=j$ the common width is exactly $2s$.
\end{prop}

\begin{proof}
Fix $p\mid t$ and again write $a=3v_p(t)$. Before invoking \eqref{eq:spacing} the maximizing-set argument already gave \eqref{eq:jump}, now with increments $\pm a k_j$. Measure offsets from the minimum $x_0$ in units of $a$.
The first task forces $0,1$. Once $0,\ldots,2k_j-1$ occur, so do $0,\ldots,k_{j+1}-1$. From each of the latter values a negative jump for the next task would go below the minimum. Hence $k_{j+1},\ldots,2k_{j+1}-1$ occur as well. Induction gives $N$ distinct values. In minimum format each occurs once. The preceding induction reaches each new offset by positive steps, so the same argument with the grouped tensors gives the determinantal and height lower bounds.

Put $m_0=k_s$ and take $S=\{0,\ldots,2m_0-1\}$, with the nontrivial automorphism $\sigma$ acting by $\bar z=2m_0-1-z$. Identify $\om=\{1,\sigma\}$. Each $p\mid t$ splits completely. Choose $\PP\mid p$ with $v_\PP(\beta)>0$ and use $a=3v_p(t)$ to set
\begin{equation}\label{eq:numbered-display-common-10}
           c_\PP(z)=az,\qquad c_{\sigma\PP}(z)=a\bar z .
\end{equation}
Set the other potentials to zero. All tasks use these same equivariant potentials.
Number the target blocks $0,1$. For $z<m_0$ send the source embeddings $1,\sigma$ respectively to blocks $0,1$. For $z\ge m_0$ interchange the target blocks. For task $k=k_j$ specify the target embedding and state by
\begin{equation}\label{eq:numbered-display-common-11}
\begin{array}{c|c|c}
  &\text{Source state}&(\nu,z')\\ \hline
 \text{Heavy}&0\le z<m_0&(\sigma,z+k)\\
 \text{Heavy}&m_0\le z<2m_0&(1,z-k)\\ \hline
 \text{Ordinary}&0\le z<k&(\sigma,z)\\
 \text{Ordinary}&k\le z<m_0&(1,z-k)\\
 \text{Ordinary}&m_0\le z<2m_0-k&(\sigma,z+k)\\
 \text{Ordinary}&2m_0-k\le z<2m_0&(1,z).
\end{array}
\end{equation}
Conjugating both the source embedding and the state leaves the target block fixed and sends $(\nu,z')$ to $(\sigma\nu,\overline{z'})$. In each target block the states received by embedding $\sigma$ fall into the intervals $[0,k)$, $[k,m_0+k)$ and $[m_0+k,2m_0)$, without repetitions. Symmetry handles embedding $1$, proving equivariant bijectivity. Empty intervals contribute nothing.

At $\PP$ the target weight has valuation $2ak\onet_{\nu=1}$. The heavy source weight $N_{E/\Q}(\alpha_j)$ has valuation $2ak$, and $3v_p(D_j)=ak$. Thus the edge weights for the heavy and ordinary blocks are respectively
\begin{equation}\label{eq:numbered-display-common-12}
              ak-2ak\onet_{\nu=1},\qquad -ak-2ak\onet_{\nu=1}.
\end{equation}
The heavy potential increments in the lower and upper halves are respectively $ak$ and $-ak$, equal to the edge weights. Ordinary increments are at least $-ak$ and their weights at most $-ak$. Symmetry gives the same conclusion at $\sigma\PP$.
Even when tasks change at every step of a closed walk, the total weight is bounded above by the total change of the same potential, which is zero. The sufficiency proof of \thref{t:matching} gives a shared witness of width $N$. On each two-point orbit the potentials sum to $a(N-1)$ and over all states they are $0,a,\ldots,(N-1)a$. Choose short bases orbit by orbit and compute the local determinantal divisors as in the last two parts of the proof of \thref{t:joint}.
\end{proof}

\section{Exact values in cubic and quartic fields}\label{s:examples}

For $R=\Z[\theta]$, with $\theta$ of monic minimal polynomial $f$, use the power basis. The columns of the inverse evaluation matrix are the coefficient vectors of the Lagrange polynomials $f(x)/((x-\tau\theta)f'(\tau\theta))$. Thus integrality of $H/f'(\theta)$ suffices for the choice of $H$.

\subsection{Equal norm and denominator, a factor of two in width}\label{ss:cubic}

Take $E=\Q(\theta)$ from the two polynomials in \sect{s:intro}, namely $f_+$ and $f_-$. The first has no rational root. The second is Eisenstein at $2$. Their discriminants are $49$ and $-108$, so the Galois groups are $\mathrm{C}_3$ and $\mathfrak S_3$ respectively. Reduction modulo $f_\pm$ gives
\begin{equation}\label{eq:numbered-display-examples-01}
       \frac{7}{f_+'(\theta)}=2\theta^2+\theta-3,\qquad
       \frac{6}{f_-'(\theta)}=-\theta ,
\end{equation}
where $\theta$ is the respective root. We may take $H_+=7$ and $H_-=6$. Modulo $7$ we have $f_+=(x-2)^3$, whereas $f_-$ reduces modulo $2$ to $x^3$ and modulo $3$ to $(x-1)^3$. Thus both orders meet the hypotheses of \thref{t:full} on $H$ and the local fibers at its prime factors.

Set $\beta=3-\theta$ and $\alpha=\beta^e$ with $e=7$ or $9$. The norm of $\beta$ is the prime $29$. At $29$ the normal closure is unramified, so the three nonnegative integer valuations sum to one and just one is positive. This also shows $\alpha\notin29R$. By \eqref{eq:UV} and \eqref{eq:scalar}, both choices of $e$ give $U=29^2$ and $V_0=V=29^3$. Consequently
\begin{equation}\label{eq:cubicall}
              \allD_\pm=29^3\N\ \cup\ H_\pm29^2\N .
\end{equation}
On the first set in \eqref{eq:cubicall} we have $\mu=1$. On the second set minus the first, $\mu_+=3$ and $\mu_-=6$. Table~\ref{tab:cubic} uses the same $D=42\cdot29^2=35322$ for both fields. The choice $e=7$ gives strict inequality $3\delta_{29}<e$, whereas $e=9$ gives equality.

\begin{table}[H]
\centering
\caption{Cubic fields at the common denominator $35322$}\label{tab:cubic}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
$e$ & $\delta_{29}$ & $\kappa_{29}$ & Cyclic $\mu$ & Nonnormal $\mu$\\
\midrule
$7$ & $1$ & $3$ & $3$ & $6$\\
$9$ & $3$ & $3$ & $3$ & $6$\\
\bottomrule
\end{tabular}
\end{table}

We give a construction that translates directly into matrices. In the cyclic case take $T=R$ with $\sigma\theta=\theta^2-2$. In the nonnormal case take $T=\Z[\theta,\zeta_3]$ in the normal closure, with $\zeta_3$ a primitive cube root of unity, $\sigma\theta=\zeta_3\theta$ and $\sigma\zeta_3=\zeta_3$. A basis of $T$ is $\theta^a\zeta_3^b$ for $0\le a<3,\ 0\le b<2$, since $[M:E]=2$. In both cases put
\begin{equation}\label{eq:numbered-display-examples-02}
 \beta_j=\sigma^j\beta,\qquad \delta=e-6,\qquad
 \gamma=\beta_0^{2\delta}\beta_2^\delta,\qquad (w_0,w_1,w_2)=(1,29^e,1).
\end{equation}
Over $T$ take $K=C_\gamma$. After splitting the $R$ factor write $x_{r,j}$ for the coordinate in outer block $r$ at embedding $\sigma^j|_E$. Use the same map $L$ on the two target inputs and $Q$ on the source output,
\begin{equation}\label{eq:cubemaps}
 (Lx)_{j,r}=H_\pm\sigma^{-j}(x_{r,j}),\qquad
 (Qz)_{r,j}=H_\pm\,q_j\sigma^j(z_{j,r}),\qquad
 q_j=29^6\frac{\sigma^j(\alpha)\gamma}{w_j\sigma^j(\gamma)} .
\end{equation}
From $\beta_0\beta_1\beta_2=29$ we get
\begin{equation}\label{eq:numbered-display-examples-03}
       (q_0,q_1,q_2)=(29^6\alpha,\ \beta_1^{e-3\delta},\
                      29^{6-\delta}\beta_2^e\beta_0^{3\delta}).
\end{equation}
These three numbers belong to $T$. Since the entries of $H_\pm P^{-1}$ are in $T$, the maps in \eqref{eq:cubemaps} are integral in the original bases. Perform weighted multiplication at the source coordinate $(j,r)$ and then apply $Q$. The coefficient is $H_\pm^3q_j w_j\sigma^j(\gamma)=(H_\pm29^2)^3\sigma^j(\alpha)\gamma$. This verifies the identity at the least feasible denominator $H_\pm29^2$. Scaling each site matrix by $42/H_\pm$ gives the common denominator in the table.

In the nonnormal case $[M:E]=2$. By \thref{t:cost} the simultaneous minima of the determinantal divisors come from the sequence $1,1,29^\delta,29^\delta,29^{2\delta},29^{2\delta}$. The duplicate exponents reflect the two primitive summands in each group.

\subsection{A cyclic quartic field}

Take a primitive fifth root $\theta=\zeta_5$, $f=x^4+x^3+x^2+x+1$ and $\sigma\theta=\theta^2$. With $H=5$ we have $5/f'(\theta)=\theta^2-\theta$ and $f\bmod5=(x-1)^4$. Set $\beta=2-\theta$, so $N_{E/\Q}\beta=31$, and take $\alpha=\beta^{12}$.
Since $31$ is unramified and $\beta$ has prime norm, the valuations are concentrated, the conjugate principal ideals are pairwise comaximal and $V_0=V$. By \thref{t:full} and \eqref{eq:familyk},
\begin{equation}\label{eq:numbered-display-examples-04}
      \allD=31^4\N\cup 5\cdot31^3\N,\qquad
      \mu(148955)=4 .
\end{equation}
At $D=5\cdot31^3=148955$ take $\gamma=\beta^9(\sigma^2\beta)^3(\sigma^3\beta)^6$. All three flattenings of $C_\gamma$ have Smith invariant factors $(1,31^3,31^6,31^9)$.

\subsection{A quartic generator requiring only two dimensions}\label{ss:bq}

\begin{prop}[A two-dimensional witness in a biquadratic field]\label{p:bq}
Take $E=\Q(i,\sqrt2)$, $R=\Z[i,\sqrt2]$, $u=1+\sqrt2$ and $\alpha=u(2+i)^6$. Then $\Q(\alpha)=E$ and $m=5^{12}$. For both \eqref{eq:family} and the two-block problem with only one ordinary block, we have
\begin{equation}\label{eq:numbered-display-examples-05}
        \allD=250\N\cup625\N,\qquad
        \mu(D)=
        \begin{cases}
          1&625\mid D,\\
          2&250\mid D,\quad625\nmid D,\\ \infty&250\nmid D,\quad625\nmid D .
        \end{cases}
\end{equation}
\end{prop}
\begin{proof}
Write $\alpha_0=(2+i)^6=-117+44i$. Since $u^{-1}=\sqrt2-1$, the quartic norm is $m=5^{12}$. Changing the sign of either $i$ or $\sqrt2$ alone does not fix $\alpha$. If changing both fixed $\alpha$, then $\overline{\alpha_0}/\alpha_0=(1+\sqrt2)/(1-\sqrt2)=-3-2\sqrt2$ would belong to $\Q(i)\cap\Q(\sqrt2)=\Q$, a contradiction.

For the basis $1,\sqrt2,i,i\sqrt2$ the diagonal trace matrix has entries $4,8,-4,-8$, so we can take $H=8$. At $5$ the four valuations are $6,6,0,0$ in some order.
\propref{p:budget} forces $125\mid D$. If $D$ is odd, use $R/2R\simeq\F_2[s,t]/(s^2,t^2)$ with $s=i+1,t=\sqrt2$. Since $\alpha\notin5R$, it follows from \propref{p:missing} that $625\mid D$.
If $D$ is even, then $250\mid D$. For a scalar witness, even when $D$ is even, the first part of \lemref{l:scalar} applied to the weight $5^{12}$ at a place where $\alpha$ has valuation zero gives $12\le3v_5(D)$. This applies to both two and four blocks. Conversely, at $625$ correct the outputs directly block by block.

It remains to construct a two-dimensional witness at $250$. Start with the Gaussian integers and take $\beta=2+i$ and $H=2$. The sum of the ideals generated by $\beta,\bar\beta$ contains both $4$ and $5$, so they are comaximal.
Applying \corref{c:infinite} with $d=2,k=1$ gives at denominator $10$ the conversion $A_{\Z[i]}\oplus n A_{\Z[i]}\to C_{\alpha_0}^{\oplus2}$ with $n=5^6$ and catalyst $C_{(2+i)^3}$ over the Gaussian order. Tensor the site maps with the identity maps on the multiplication tensor of $\Z[\sqrt2]$. This gives a conversion over $R$ with the same two-dimensional catalyst.
First multiply the first ordinary output by $n$, taking $A\oplus n^2 A$ to $n(A\oplus nA)$. Then apply the conversion just constructed and multiply both outputs by $u$. The factor is precisely $n\cdot10^3=250^3$.
For the two additional blocks in the four-block problem take identity maps on the inputs and multiply the outputs by $250^3\alpha$, keeping the same catalyst. Sitewise scaling gives every multiple of the denominator.
\end{proof}

This example retains both a field generator and four summands. The distribution of valuations among embeddings matters. Here two positions share the valuation at one prime, so the group-order bound under concentration no longer applies.

The example also tests squarefreeness in \thref{t:full}. Here $H=8$, $U=125$ and $V_0=625$, yet $250$ is divisible by neither $625$ nor $8\cdot125$. Simply dropping squarefreeness would omit feasible denominators.

\subsection{One source and denominator, widths two and six}\label{ss:same}

Retain $E=\Q(i,\sqrt2)$, $R=\Z[i,\sqrt2]$ and $H=8$. For four blocks fix
\begin{equation}\label{eq:numbered-display-examples-06}
 D=8\cdot17=136,\qquad
 \alpha_1=\bigl(1+(1+i)\sqrt2\bigr)^4,\qquad
 \alpha_2=(1+\sqrt2)(4+i)^2 .
\end{equation}
Both elements generate $E$ and have norm $m=17^4$, yet $\mu_1(D)=6$ and $\mu_2(D)=2$.

Indeed, the relative norm of $1+(1+i)\sqrt2$ over $\Q(i)$ is $1-4i$, giving absolute norm $17$. Since $17$ is unramified, the valuations of $\alpha_1$ are $4,0,0,0$. Concentration and regularity exclude any nonidentity automorphism fixing $\alpha_1$.
Here $U=17$ and $\delta_{17}=1$. The group $G=\mathrm{C}_2\times \mathrm{C}_2$ acts regularly and has no four-cycle. Case (ii) of \thref{t:main} gives $\mu_1(D)=6$.

On the other hand $(4+i)^2=15+8i$, so $\alpha_2$ is fixed by no nontrivial sign change of $i,\sqrt2$. Its norm is $17^4$.
Identify $G=\om$ with $\F_2^2$, where $(u,v)$ multiplies $\sqrt2$ and $i$ by the respective signs $(-1)^u,(-1)^v$. For each $\PP\mid17$ there is a unique $w_\PP\in\F_2$ with $4+(-1)^{w_\PP}i\in\PP$, since the two candidates have product $17$ and sum $8$. Thus $\ord_\PP((u,v)\alpha_2)=2\mathbf 1_{v=w_\PP}$.
For a scalar witness \lemref{l:scalar} at a place of target valuation zero would give $4\le3v_{17}(D)=3$, a contradiction.

Take $S=\F_2$ with $(u,v)$ acting by $z\mapsto z+v$. Index the outer blocks on both sides by $(a,b)\in\F_2^2$, with heavy block $(0,1)$, and set
\begin{equation}\label{eq:numbered-display-examples-07}
 z'=\begin{cases}z+1,&(a,b)=(0,1),\\ z,&\text{otherwise}.\end{cases}
 \qquad
 ((a,b),(u,v),z)\longmapsto
       ((a,v-z),(u,z'+b),z').
\end{equation}
The action translates $v,z,z'$ simultaneously, and also translates the first source and target embedding coordinates together. This gives equivariance. From the target read $a,u,z'$, subtract $z'$ from the second embedding coordinate to recover $b$, then recover $z$ and $v$ successively. Thus the map is bijective.
Since $w_{(u,v)\PP}=w_\PP+v$, at $\PP\mid17$ take $c_\PP(z)=\mathbf 1_{z=w_\PP}$ and take zero elsewhere. These potentials are equivariant. On a heavy edge the second target embedding coordinate is $z$ and the potential increment $1-2\mathbf 1_{z=w_\PP}$ equals the edge weight. Ordinary edges are loops of nonpositive weight. By \thref{t:matching} we obtain $\mu_2(D)=2$.

\subsection{A six-dimensional witness under concentration without a four-cycle}\label{ss:six}

Now take $E=\Q(\sqrt2,\sqrt3)$ and $R=\Z[\sqrt2,\sqrt3]$. For the basis $1,\sqrt2,\sqrt3,\sqrt6$ the diagonal trace matrix has entries $4,8,12,24$, so take $H=24$. Put
\begin{equation}\label{eq:numbered-display-examples-08}
    \beta=4+\sqrt2+\sqrt3,\qquad \alpha=\beta^4,\qquad D=24\cdot97=2328.
\end{equation}
Eliminating $\sqrt3$ and then $\sqrt2$ gives $N\beta=15^2-2\cdot 8^2=97$. Thus $m=97^4$, $U=97$, and concentration holds at $97$ with deficit one. The group $G=\mathrm{C}_2\times \mathrm{C}_2$ acts regularly and has no four-cycle. By \thref{t:main} we have $\mu(2328)=6$. If one effective dimension is six, \thref{t:orbitGap} identifies the rational center with the product of $E$ and a quadratic subfield.

We give explicit bases for the calculation. Let $a,b$ change the respective signs of $\sqrt2,\sqrt3$ and order the group as $1,a,b,ab$. Take $\tau_0=1$ and $J=\langle a\rangle$. In \propref{p:pairUpper} the exponent vectors corresponding to $X_1,Y_J$ are respectively
\begin{equation}\label{eq:numbered-display-examples-09}
        \mathbf u=(0,4,2,2),\qquad \mathbf v=(3,3,1,1).
\end{equation}
Write $\gamma(\mathbf w)=\prod_{g\in G}g(\beta)^{w_g}$ and take $\gamma_X=\gamma(\mathbf u)$ and $\gamma_Y=\gamma(\mathbf v)\in\Z[\sqrt3]$. On $R$ and $\Z[\sqrt3]$ use the direct sum of $C_{\gamma_X}$ and $C_{\gamma_Y}$ respectively as the catalyst. At the states $z=X_g,Y_{gJ}$ write the corresponding multipliers as $\gamma_z=g(\gamma_X),g(\gamma_Y)$.
Let $i=(j,\tau,z)$ and $\pi i=(k,\nu,z')$. In the original multiplication bases the output ratio is
\begin{equation}\label{eq:numbered-display-examples-10}
           97^3\,\nu(\alpha)\,\gamma_{z'}/(x_j\gamma_z).
\end{equation}
The four conjugate factors all have nonnegative exponents. For heavy edges the vector increment formula makes every exponent zero. Ordinary edges following the same route add four to each exponent. Ordinary loops give the assertion directly.
All coordinates lie in $R$ and $HP^{-1}$ has entries in $R$. The recovered coordinate at $Y_J$ is fixed by $a$, hence belongs to $R^{J}=\Z[\sqrt3]$. Taking the two directions in \eqref{eq:ratio} gives an integer witness. The six states form two Galois orbits of sizes four and two. For this witness the two center factors are $E$ and $E^J=\Q(\sqrt3)$.

\section{Open questions}\label{s:questions}

\noindent\textbf{Width in the third case.}
Assume concentration and a positive deficit at a good prime, $HU\mid D$ and $(m,H)=1$. If the action of $G$ contains neither a $d$-cycle nor an element with exactly two cycles of equal length, \thref{t:main} gives $2|G|\le\mu(D)\le d|G|$.
For example, the regular group $\mathrm{C}_2^3$ has no cycles longer than two. By \lemref{l:orbitcycle} we have $\mu(D)\ge\lceil 8(1+1/2+1/3+1/4)\rceil=17$. In the proof of the lemma the third orbit has stabilizer of order at most three dividing eight, hence at most two. This improves the lower bound to eighteen. How can one read the minimum directly from the group action and the valuation table?

\medskip\noindent\textbf{Partially cleared splitting denominators.}
When $0<v_\ell(D)<v_\ell(H)$ the local site matrices need not be invertible, while \eqref{eq:sandwich} may lose too much. Can the reductions of the order modulo $\ell^j$ determine all feasible denominators beyond the two sets in \eqref{eq:full}?

\medskip\noindent\textbf{Lattices in minimum format.}
Center recovery determines the rational multiplication algebra, and the determinantal divisors give necessary divisibility conditions. Can one classify, up to integral unimodular equivalence at the three sites, the tensors attaining all bounds in \eqref{eq:divisors} simultaneously? Such a classification must account for the lattices at different sites and the multiplication between them. Classifying the three flattenings separately leaves this compatibility unresolved.

\medskip\noindent{\small\textbf{Acknowledgments and disclosures.}\quad This work grew out of the authors' study of quadratic orders and early discussions of shared catalysis. The authors used ChatGPT Pro to assist with mathematical derivations, proof checking and editing. The mathematical text is licensed under CC BY 4.0.\par}

\pdfbookmark[1]{References}{bibliography}
\begingroup
\small\linespread{1.04}\selectfont\raggedright

\endgroup

\begin{thebibliography}{18}
\bibitem{milne2020}
James~S. Milne.
\newblock Algebraic number theory, 2020.
\newblock \url{https://www.jmilne.org/math/CourseNotes/ANT.pdf}.
\newblock Version 3.08, July 19, 2020.

\bibitem{strassen}
Volker Strassen.
\newblock The asymptotic spectrum of tensors.
\newblock \emph{Journal f{\"u}r die reine und angewandte Mathematik},
  384:\penalty0 102--152, 1988.
\newblock \doi{10.1515/crll.1988.384.102}.

\bibitem{openaiATG2026}
{OpenAI}.
\newblock Arithmetic tensor geometry.
\newblock OpenAI Math Release preprint, 2026.
\newblock \href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{Original release (PDF)}.
\newblock December 11 edition.

\bibitem{adelic}
{OpenAI}.
\newblock Simultaneous adelic comparison and arithmetic tensor geometry.
\newblock OpenAI Math Release preprint, 2026.
\newblock \href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026/paper.pdf}{Original release (PDF)}.
\newblock December 14 edition.

\bibitem{jp}
Daniel Jonathan and Martin~B. Plenio.
\newblock Entanglement-assisted local manipulation of pure quantum states.
\newblock \emph{Physical Review Letters}, 83:\penalty0 3566--3569, 1999.
\newblock \doi{10.1103/PhysRevLett.83.3566}.

\bibitem{chen}
Lin Chen, Eric Chitambar, Runyao Duan, Zhengfeng Ji, and Andreas Winter.
\newblock Tensor rank and stochastic entanglement catalysis for multipartite
  pure states.
\newblock \emph{Physical Review Letters}, 105:\penalty0 200501, 2010.
\newblock \doi{10.1103/PhysRevLett.105.200501}.

\bibitem{fritz2017}
Tobias Fritz.
\newblock Resource convertibility and ordered commutative monoids.
\newblock \emph{Mathematical Structures in Computer Science}, 27\penalty0
  (6):\penalty0 850--938, 2017.
\newblock \doi{10.1017/S0960129515000444}.

\bibitem{daftuar}
Sumit Daftuar and Matthew Klimesh.
\newblock Mathematical structure of entanglement catalysis.
\newblock \emph{Physical Review A}, 64:\penalty0 042314, 2001.
\newblock \doi{10.1103/PhysRevA.64.042314}.

\bibitem{fritz2024}
Tobias Fritz.
\newblock Characterizing the asymptotic and catalytic stochastic orders on
  topological abelian groups.
\newblock \emph{Bernoulli}, 30\penalty0 (4):\penalty0 2932--2954, 2024.
\newblock \doi{10.3150/23-BEJ1700}.

\bibitem{diao}
ZiBo Diao.
\newblock The tensor spectrum of stabilizer states and the failure of
  cancellation.
\newblock Hexagon preprint 2612.01744v1, 2026.
\newblock \href{https://hexagonmath.org/pdf/2612.01744v1\#page=8}{PDF, p.~8}.

\bibitem{bhargava}
Manjul Bhargava.
\newblock Higher composition laws {I}: {A} new view on {Gauss} composition, and
  quadratic generalizations.
\newblock \emph{Annals of Mathematics}, 159\penalty0 (1):\penalty0 217--250,
  2004.
\newblock \doi{10.4007/annals.2004.159.217}.

\bibitem{alasmari}
Fahad Alasmari.
\newblock Arithmetic tensor geometry: {A} sharp local--global principle for
  integral restrictions of diagonal tensors.
\newblock Hexagon preprint 2612.04054v1, 2026.
\newblock \href{https://hexagonmath.org/pdf/2612.04054v1\#page=2}{PDF, p.~2}.

\bibitem{centers2023}
Hua-Lin Huang, Huajun Lu, Yu~Ye, and Chi Zhang.
\newblock Centers of multilinear forms and applications.
\newblock \emph{Linear Algebra and its Applications}, 673:\penalty0 160--176,
  2023.
\newblock \doi{10.1016/j.laa.2023.05.012}.

\bibitem{clrs}
Thomas~H. Cormen, Charles~E. Leiserson, Ronald~L. Rivest, and Clifford Stein.
\newblock \emph{Introduction to Algorithms}.
\newblock MIT Press, Cambridge, MA, third edition, 2009.
\newblock \href{https://mitpress.mit.edu/9780262033848/introduction-to-algorithms/}{ISBN 9780262033848}.

\bibitem{stacks}
{The Stacks Project Authors}.
\newblock Schemes {\'e}tale over a point, {Lemma} 58.2.2.
\newblock The Stacks Project, Tag 03QR, 2026.
\newblock \url{https://stacks.math.columbia.edu/tag/03QR}.
\newblock Accessed 25 December 2026.

\bibitem{idempotents}
{The Stacks Project Authors}.
\newblock Locally nilpotent ideals, {Lemma} 10.32.6.
\newblock The Stacks Project, Tag 00J9, 2026.
\newblock \url{https://stacks.math.columbia.edu/tag/00J9}.
\newblock Accessed 25 December 2026.

\bibitem{zariskiidempotents}
{The Stacks Project Authors}.
\newblock Zariski pairs, {Lemma} 15.10.2.
\newblock The Stacks Project, Tag 09XF, 2026.
\newblock \url{https://stacks.math.columbia.edu/tag/09XF}.
\newblock Accessed 25 December 2026.

\bibitem{stanley2016}
Richard~P. Stanley.
\newblock {Smith} normal form in combinatorics.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 144:\penalty0
  476--495, 2016.
\newblock \doi{10.1016/j.jcta.2016.06.013}.

\end{thebibliography}
\end{document}